\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Go with situational superko and a succinct history is EXPSPACE-complete, and tight all-ko superko games are in PSPACE},pdfauthor={Yan Ru Pei},pdfkeywords={computational complexity, Go, superko, positional superko, situational superko, natural situational superko, New Zealand rules, EXPSPACE-completeness, succinct game history, ko, undirected vertex geography, maximum matching, Gallai-Edmonds structure theorem, capture cycle, PSPACE, combinatorial games}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{inp}[lemma]{Input}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{remark}[lemma]{Remark}
\newtheorem{example}[lemma]{Example}

\newcommand{\EXPSPACE}{\mathsf{EXPSPACE}}
\newcommand{\EXPTIME}{\mathsf{EXPTIME}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\opp}{\operatorname{opp}}

\newcommand{\BW}{\mathrm{BW}}
\newcommand{\WW}{\mathrm{WW}}
\newcommand{\Nn}{\mathrm{N}}
\newcommand{\col}{\mathrm{col}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\Css}{C_{\mathrm{SSK}}}
\newcommand{\Cnz}{C_{\mathrm{NZ}}}
\newcommand{\Cboth}{C_{\mathrm{both}}}
\newcommand{\Prob}[1]{\textnormal{\textsc{#1}}}
\newcommand{\GD}{\mathcal D}
\newcommand{\GA}{\mathcal A}
\newcommand{\GC}{\mathcal C}
\newcommand{\lib}{\operatorname{lib}}

\newcommand{\bst}[2]{\fill[black] (#1,#2) circle (0.42);}
\newcommand{\wst}[2]{\filldraw[fill=white,draw=black,line width=0.5pt] (#1,#2) circle (0.42);}

\title{Go with situational superko and a succinct history is EXPSPACE-complete, and tight all-ko superko games are in PSPACE}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{December 2, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24769069}{DOI 10.5281/zenodo.24769069}}}

\begin{document}
\maketitle

\begin{abstract}
Bl\"aser and Czerner proved that Go with positional superko is $\EXPSPACE$-complete when the game history is given succinctly, by a Boolean circuit. We prove the same for situational superko under three readings of the rule, with the history given as a circuit on pairs (board, player): the AGA rule (no play may recreate an earlier board with the same player to move; suicide forbidden), the New Zealand rule (no play may recreate a board that followed one of the mover's own earlier moves; suicide allowed), and natural situational superko (no play may recreate a board that the mover earlier created by a play; suicide forbidden or allowed). In all three the game ends at two consecutive passes and is scored by area as the board stands, with any fixed komi. Under the AGA and New Zealand rules the hard instances are the final board and exact history record of a legal game from the empty board; under natural situational superko this holds with four ko gadgets and a new history writer, while with the original two the hardness uses a history that is not shown to be the record of a legal game. Under New Zealand rules a two-stone suicide adds a move to Bl\"aser and Czerner's 4-move cycle, and their reduction from Static Geography fails on general instances; it holds on the instances their reduction chain produces. We also prove their capture-wins theorem for scoring as the board stands. Second, the game of $n$ simple kos under superko is undirected vertex geography on two adjacent layers of the hypercube $\{0,1\}^n$, so positional and situational superko coincide on it. For tight families of Go positions whose value is that of such a game, with exits decidable in polynomial space, the Fraenkel--Scheinerman--Ullman matching criterion and the quasi-NC bipartite matching algorithm of Fenner, Gurjar and Thierauf put the winner in $\PSPACE$, sharpening the $\EXPTIME$ bound noted by Hearn and by Demaine and Hearn; a polynomial-time reduction to such positions that also outputs the ko data cannot show $\EXPTIME$-hardness of positional or situational superko Go from a position unless $\EXPTIME=\PSPACE$. For ko variables with an independent clock we show that no tick schedule keeps the two-sided immediate-retake ban of a basic-ko formula game, that a defender-owned tempo-neutral clock with expiry scored for him makes the game trivial, and that ticks paid for by one player's tempo give $\PSPACE$ when exits are decidable in polynomial space. Version~2 adds the following. If one player may reset the superko history at any of his turns, as a tick of an independent clock that only he can start does, then when that player moves first he wins the ko game exactly when he wins it without resets, and for every supply of resets and either first mover the winner is decidable in polynomial space when exits are; the proof uses the Gallai--Edmonds structure theorem. So a polynomial-time reduction to tight ko positions with such a clock, which also outputs the ko data, cannot show $\EXPTIME$-hardness of positional superko Go from a position unless $\EXPTIME=\PSPACE$, whatever the clock is made of. Under positional superko with area scoring as the board stands, simple kos are equal-valued, and families of disjoint simple kos with tight non-ko moves and exits decidable in polynomial space stay in $\PSPACE$ when passes do not lose. Every two-way edge of the position graph is a simple-ko capture pair, apart from a placement followed by a two-stone suicide when suicide is allowed. With suicide forbidden, every cycle of three positions is the shape sending two, returning one, which on boards with both sides at least 2 the opponent can block with one play in one of its states; no cycle of four distinct positions with alternating colours has two capturing replies, so a toggle made of two ataris on chains that are never captured, each parried by the saving reply, is a double ko; and a threat whose only parry would recreate a position wins, which reads Bl\"aser and Czerner's Hypercube Game as a ko fight with gadget threats, a reading and not a reduction. Two architectures of version~1 remain open, and we state the remaining open steps: a toggle gadget, a game in which players may delete each other's bits, cycles in which every play captures, and coupled kos. Nothing is claimed for superko Go given only a position or an explicit history beyond these obstructions.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

Generalized Go is played on an $N\times N$ board, and the decision problem asks whether Black has a winning strategy from a given position. Lichtenstein and Sipser proved it $\PSPACE$-hard \cite{ls80}, and Robson proved it $\EXPTIME$-complete under the basic ko rule, which forbids only the immediate recapture of a single stone \cite{rob83} (as reported in \cite{dh09,tf07,ct01}). Restricted questions are hard too: ladders are $\PSPACE$-complete \cite{ct01} and endgames $\PSPACE$-hard \cite{wolfe02}. Many rulesets replace the basic ko rule by a \emph{superko} rule, which forbids recreating any earlier whole-board position. Under \emph{positional} superko the position is the board; under \emph{situational} superko it is the board together with the player to move \cite{tt,aga91}. Robson showed that adding a no-repetition rule to certain $\EXPTIME$-complete formula games of Stockmeyer and Chandra \cite{sc79} makes them $\EXPSPACE$-complete \cite{rob84} (as reported in \cite[\S6.3]{hearn06}), but for Go with superko the known bounds were $\PSPACE$-hard and in $\EXPSPACE$ \cite[\S4.5]{dh09}, \cite[Thm.~1]{sty15}. Bl\"aser and Czerner proved that Go under Chinese rules (positional superko, suicide forbidden, area scoring) is $\EXPSPACE$-complete when the game history is given succinctly, as a circuit that decides membership of a board in the history \cite[Thm.~1.1]{bc26}.

\paragraph{The question.} Hearn wrote: ``It is rather remarkable, therefore, that the complexity of Go with the addition of the superko rule, as used for example in China and in the USA, is still unresolved'' \cite[p.~122]{hearn06}. Saffidine, Teytaud and Yen: ``So the actual complexity of Go with Chinese rules is open and might lie anywhere between pspace and expspace'' \cite[\S3.2]{sty15}. Bl\"aser and Czerner settle the succinct-history form for positional superko and note that ``our hardness proofs work for other rule sets that include a positional no-repetition rule'' \cite[p.~3]{bc26}; they write: ``We leave it as an open question whether Go under Chinese rules is EXPSPACE-complete when the game history is given explicitly or only the position is given'' \cite[p.~4]{bc26}. The rules of the American Go Association and of New Zealand are situational \cite{aga91,nz}, although surveys describe the USA and New Zealand rule as one ``which prohibits recreation of any former board position'' \cite[\S4.5]{dh09}. The difference is real: Tromp and Farneb\"ack observe that games under positional superko are simple paths in the position graph, while ``With Situational SuperKo, the corresponding paths are not necessarily simple, and a position can be visited twice (once by each player)'' \cite[p.~6]{tf07}. On the other side, Hearn notes why the classical ko constructions cannot give more than $\EXPTIME$ under superko: ``If all dynamic state is to be encoded in kos, then the problem is in fact in EXPTIME, because it is an instance of Generalized Geography on an undirected graph, which is polynomial in the input size'' \cite[p.~122]{hearn06}; Demaine and Hearn state the same via Undirected Vertex Geography \cite[\S4.5]{dh09}.

\paragraph{Situational superko with a succinct history.} The decision problems are defined in Section~\ref{sec:rules} (Definition~\ref{def:problems}). In all of them the history is a circuit on pairs (board, player), Black moves first, two consecutive passes end the game, and the board is scored by area as it stands with a fixed komi $\xi$.

\begin{theorem}\label{thm:main}
For every fixed komi $\xi$, each of the following problems is $\EXPSPACE$-complete.
\begin{itemize}
\item[(a)] \Prob{SSK-Win}(succinct history): AGA situational superko, suicide forbidden. Hardness holds already for instances whose starting board $p_0$ and initial record $S_0$ are the final board and the exact situation record of a game from the empty board, Black first, that is legal under AGA situational superko.
\item[(b)] \Prob{NZ-Win}(succinct history): New Zealand situational superko, suicide allowed. Hardness holds with the same reachability; $S_0$ is then the exact New Zealand record of that game, which lacks the initial pair (empty board, Black).
\item[(c)] \Prob{NSSK-Win}(succinct history): natural situational superko, with suicide forbidden and with suicide allowed. Hardness holds already for instances whose $p_0$ and $S_0$ are the final board and the exact NSSK record of a game from the empty board that is legal under natural situational superko; these instances use four ko gadgets. With Bl\"aser and Czerner's two ko gadgets, our hardness proof uses a history circuit that need not be, and is not shown to be, the record of a legal game.
\end{itemize}
\end{theorem}

The reduction chain and the gadgets are Bl\"aser and Czerner's (Section~\ref{sec:bc}). What the transfer to situational rules needs is bookkeeping of who is to move, and three of their steps change. (i) Their history writer plays the two ko moves at each configuration in the same colour, so the opponent passes in between; under situational superko these passes record every premarked board with both players to move, which is what freezes the kos and enforces the premarking (Lemmas~\ref{lem:legal}--\ref{lem:obs}); the exact record is decided by a polynomial-size circuit on pairs (Lemma~\ref{lem:circuit}). (ii) Under New Zealand rules suicide is allowed, and in state C of their 4-move cycle a White two-stone suicide returns the gadget to state B (Figure~\ref{fig:cycle}). This adds White edges to Static Geography, and their Theorem~4.2 (Static Geography reduces to Go) fails for general instances (Lemma~\ref{lem:nz}(b)); it holds for the instances their reduction chain produces (Lemma~\ref{lem:nz}(c),(d)). (iii) Under natural situational superko passes record nothing, and their writer neither freezes the kos nor enforces the premarking (Lemma~\ref{lem:nssk}(a)); with four ko gadgets a new writer, found by exhaustive search and checkable by hand from a table of fourteen walks, produces an exact record of a legal game (Lemma~\ref{lem:writer4}). Bl\"aser and Czerner's capture-wins theorem \cite[Thm.~5.6]{bc26} is proved under dead-stone agreement; we prove it for area scoring as the board stands under all three rules (Proposition~\ref{prop:capture}).

\paragraph{All-ko superko games are in PSPACE.} A \emph{ko game} (Definition~\ref{def:kogame}) is the abstract game of $n$ simple kos with the superko rule and exits; a \emph{tight ko family} (Definition~\ref{def:tight}) is a family of Go positions whose value is that of a ko game.

\begin{theorem}\label{thm:ko}
\begin{itemize}
\item[(a)] Let a ko game be given by $n$, its start vector $S_0\in\{0,1\}^n$ and a description of its exit predicate $E$ decidable in space $\poly(n)$. Then its winner is computable in space $\poly(n)$.
\item[(b)] Let a polynomial-time reduction output, for each instance, a Go position of a tight ko family together with its ko data: the kos, $S_0$, and a description of $E$ decidable in polynomial space. Such a reduction does not show $\EXPTIME$-hardness of \Prob{PSK-Win}(position) or of \Prob{SSK-Win}(position) unless $\EXPTIME=\PSPACE$. This holds whatever the kos are used for: formula variables, a clock, or both.
\end{itemize}
\end{theorem}

The proof (Section~\ref{sec:ko}) shows that in a ko game the vectors at the two players' turns have Hamming weights $|S_0|$ and $|S_0|+1$, so positional and situational superko coincide and the game is Undirected Vertex Geography on two layers of the hypercube, with a pendant vertex for each exit. The Fraenkel--Scheinerman--Ullman criterion \cite{fsu93}, as printed by Burke, Ferland and Teng \cite[Thm.~B.1]{bft21} (we include a proof), reduces the winner to two maximum-matching sizes of a bipartite graph with up to $2^{n+1}$ vertices, and the quasi-NC algorithm of Fenner, Gurjar and Thierauf \cite[Thm.~3.1]{fgt16} computes these in space $\poly(n)$. This sharpens the $\EXPTIME$ bound of \cite[p.~122]{hearn06} and \cite[\S4.5]{dh09} to $\PSPACE$ for tight families with exits decidable in polynomial space.

\paragraph{Clocks.} Section~\ref{sec:clocks} asks what a clock attached to ko variables can do. With simple kos as the only reversible variables: if the clock takes a fresh value between two formula moves, superko cannot forbid the second from undoing the first, so no tick schedule simulates exactly a basic-ko formula game with a two-sided immediate-retake ban, such as Robson's game as reported in \cite[p.~9]{zhang19} (Lemma~\ref{lem:o3a}); a tempo-neutral clock owned by the defender, with expiry scored for him, makes a ko formula game trivial (Lemma~\ref{lem:o2}), while the analogous claim for an attacker-owned clock is false (Remark~\ref{rem:attacker}); an independent clock cannot be forced to tick in the round shape ``attacker flips, defender flips, attacker ticks'' (Lemma~\ref{lem:o3b}); and ticks that one player pays a tempo for give $\PSPACE$ when exits are decidable in polynomial space (Lemma~\ref{lem:o3c}). A clock made of simple kos falls under Theorem~\ref{thm:ko} when the family is tight and exits are decidable in polynomial space. Version~1 left three architectures open (Section~\ref{sec:routes}): (K) ko variables with a coupled, non-ko, forced clock; (K$'$) ko variables with an independent clock, not made of simple kos, that the attacker advances tempo-neutrally at will; (N) reversible variables that are not simple kos, with a forced clock. Theorem~\ref{thm:reset} below closes (K$'$) for every clock (Corollary~\ref{cor:Kprime}); (K) and (N) remain open.

\paragraph{Resets and passes.} Two hypotheses behind the obstructions above are removed in this version. The first is that no player can reset the history. Fix a ko game, a player $P$ (White or Black) and his opponent $Q$, and write $E_P$ and $E_Q$ for $E$ at $P$'s and at $Q$'s turns (by Lemma~\ref{lem:layers} the vector fixes the mover). In the \emph{reset game} $P$ may, at any of his turns, \emph{reset}: the set of visited vectors becomes $\{\text{current vector}\}$, the vector is unchanged, and $P$ moves again. Either the supply of resets is a number $N\ge0$, given in binary, or it is unlimited; a play that never ends, and a play in which $P$ has no move left after the supply runs out, are wins for $Q$. Let $V_0$ be the set of vectors $S$ at $P$'s turns such that $P$, to move at $S$ with visited set $\{S\}$, wins the ko game without resets.

\begin{theorem}\label{thm:reset}
\begin{itemize}
\item[(a)] If $P$ is to move at $S_0$ with visited set $\{S_0\}$, then for every supply (any $N\ge0$, or unlimited) $P$ wins the reset game iff $S_0\in V_0$, that is, iff $P$ wins the ko game without resets.
\item[(b)] From any start (either player to move, visited set $\{S_0\}$), and for every supply $N\ge1$ or unlimited, $P$ wins the reset game iff $P$ wins the ko game without resets in which $P$ additionally has a winning exit at every vector of $V_0$ at his turns (exit predicate $E'_P=E_P\cup V_0$, $E'_Q=E_Q$).
\item[(c)] If $E$ is decidable in space $\poly(n)$, the winner of the reset game is decidable in space $\poly(n)$, for every supply and either first mover.
\end{itemize}
\end{theorem}

A tick of an independent clock that only the attacker can start, and whose values never recur, is such a reset, so Theorem~\ref{thm:reset} closes route (K$'$) for every clock, made of kos or not (Corollary~\ref{cor:Kprime}). In the proof (Section~\ref{sec:reset}) $Q$ answers along a maximum matching of the two-layer graph that misses the vector at which the current epoch started; by the Gallai--Edmonds structure theorem every vector at $P$'s turns is then missed by some maximum matching, so a reset only makes $Q$ switch matchings.

The second hypothesis is that passes lose. Tightness (Definition~\ref{def:tight}) requires it, but in Go a pass is always legal, and under positional superko it adds nothing to the history. Write PSK-NS and PSK-TT for positional superko with suicide forbidden and allowed (Section~\ref{sec:rules}). Under area scoring of the board as it stands every simple ko is worth exactly its two points to its holder (Lemma~\ref{lem:equal}), so the score after two passes depends only on how many kos each player holds.

\begin{theorem}\label{thm:pass}
If the reversible state of a family of Go positions is $n$ disjoint simple kos with fixed surrounds, non-ko moves are tight and exits are decidable in polynomial space, then the winner of the game under PSK-NS or PSK-TT with area scoring of the board as it stands is decidable in polynomial space, whatever passes are worth.
\end{theorem}

So Theorem~\ref{thm:ko}(a) extends to all-ko families under positional superko in which passes are not losing. The proof (Section~\ref{sec:pass}) splits the ko moves into windows, one two-layer graph for each pair of adjacent Hamming weights. A pass moves the token to a neighbouring window, each layer is crossed in one direction only, and a deletion lemma derived from the Gallai--Edmonds structure theorem shows that the game equals a chain of static games, one per window (Proposition~\ref{prop:chain}).

\paragraph{Reversible elements that are not kos.} The architectures that remain open need a reversible element other than a simple ko. Sections~\ref{sec:cycles} and~\ref{sec:exchange} collect what positional superko allows locally. Every two-way edge of the position graph (two plays that undo each other) is a simple-ko capture pair; with suicide allowed the only other kind is a placement followed by a two-stone suicide of the same colour (Lemma~\ref{lem:R}). With suicide forbidden, on boards whose sides are at least $2$: every cycle of three positions is the shape known in Go as sending two, returning one (Proposition~\ref{prop:c3}), and read as a private bit it can be blocked by the opponent with one play whenever it is in the state without the owner's stones, for as long as the opponent's rescued chain stands (Corollary~\ref{cor:rescue}); no cycle of four distinct positions with alternating colours has two capturing replies (Proposition~\ref{prop:c4}), so a toggle between two positions made of two ataris on chains that are never captured, each parried by the reply that saves the chain, is a double ko (Corollary~\ref{cor:toggle}); and in a cycle in which every play captures, every play captures exactly one stone (Lemma~\ref{lem:allcap}). Under positional superko a threat whose single parry would recreate an earlier position wins (Lemma~\ref{lem:forced}). Provided the threat's own position is new, this is the revisit rule of Bl\"aser and Czerner's Hypercube Game, and Section~\ref{sec:reading} reads that game as a ko fight with gadget threats; this is a reading, not a reduction. In an abstract model of such a fight with $3$-cycle bits every play is polynomially short (Proposition~\ref{prop:short}). A computer search of small windows found no toggle among capture cycles that are not made of kos (Appendix~\ref{app:checks}); this is evidence, not proof. The open steps that remain are stated in Section~\ref{sec:open}.

\paragraph{Scope.} We claim nothing for superko Go, under any of the rules considered, when the input is only a position or a position with a polynomially long explicit history, beyond the obstructions of Theorems~\ref{thm:ko}, \ref{thm:reset} and~\ref{thm:pass} and Section~\ref{sec:clocks}; the question quoted above from \cite[p.~4]{bc26}, and its situational analogue, remain open. Theorem~\ref{thm:ko} covers tight families whose only reversible elements are simple kos and whose exits are decidable in polynomial space; it does not cover positions in which a pass is playable without losing, reversible shapes that are not simple kos, or exits not decidable in polynomial space. Theorem~\ref{thm:pass} covers the first of these under positional superko, for disjoint simple kos with fixed surrounds; we claim nothing for non-losing passes under situational superko, where a pass adds a situation to the record, nor for kos coupled through shared liberties (Example~\ref{ex:coupled}). Corollary~\ref{cor:Kprime} assumes an independent clock on which only the attacker starts ticks; a coupled clock, or ticks available to both players, are not covered. The lemmas of Section~\ref{sec:clocks} exclude only the classes they name. Sections~\ref{sec:cycles} and~\ref{sec:exchange} prove local facts about the position graph under positional superko and one statement about an abstract model of a ko fight (Proposition~\ref{prop:short}); they give no bound for Go from a position. Our rules are idealized as in \cite{bc26}: the game ends at two consecutive passes and the board is scored by area as it stands, without agreement on dead stones; the New Zealand text ends a game only by agreement, so for it this end is an idealization. The succinct-history forms of the New Zealand and NSSK problems are readings fixed here (Definition~\ref{def:problems}). Under New Zealand rules our hardness goes through Static Geography instances of a restricted form (Lemma~\ref{lem:nz}), and their Theorem~4.2 is false there for general instances. The reduction chain above Static Geography is Bl\"aser and Czerner's and is used as stated.

\paragraph{Credits.} Every construction of Sections~\ref{sec:bc}--\ref{sec:nssk} other than those listed as new below is Bl\"aser and Czerner's \cite{bc26}: succinct TQBF, the Circuit Graph Game, the Hypercube Game, Static Geography, the ko gadget, the 4-move cycle, the win condition, the parity function, the two-ko history writer, the Hamiltonian sequence and the membership argument. New here are the situation bookkeeping of their setup (Lemmas~\ref{lem:legal}--\ref{lem:obs}), the exact circuit on pairs (Lemma~\ref{lem:circuit}), the proof of their Theorem~5.6 for area as it stands (Proposition~\ref{prop:capture}), the New Zealand counterexample and the NZ-safety of their instances (Lemma~\ref{lem:nz}), the analysis under natural situational superko and the four-ko writer (Lemmas~\ref{lem:nssk} and~\ref{lem:writer4}). In Section~\ref{sec:ko} the $\EXPTIME$ bound for ko-only positions is Hearn's and Demaine and Hearn's \cite{hearn06,dh09}; the matching criterion is Fraenkel, Scheinerman and Ullman's \cite{fsu93} as printed in \cite[Thm.~B.1]{bft21}; the matching algorithm is Fenner, Gurjar and Thierauf's \cite{fgt16}; the depth-first evaluation of uniform circuits is Borodin's \cite{borodin77}, and Berkowitz's determinant algorithm \cite{berkowitz84} gives an alternative. The two-layer structure, the pendant treatment of exits and the $\PSPACE$ bound are new. The parity function $v$ of Section~\ref{sec:cycle} is Bl\"aser and Czerner's \cite[Lemma~5.9]{bc26}; the memory bit $h$ is new. Robson's games \cite{rob83,rob84} are known to us only through the descriptions in \cite{hearn06,dh09,zhang19}; nothing here depends on their content beyond the reported two-sided ban. In Sections~\ref{sec:reset} and~\ref{sec:pass} the structure theorem for maximum matchings is Gallai's and Edmonds's, used as stated in \cite[Thm.~3.2.1]{lp86}, and the matching strategy is that of the proof of the Fraenkel--Scheinerman--Ullman criterion \cite{fsu93}. Theorems~\ref{thm:reset} and~\ref{thm:pass}, Corollary~\ref{cor:Kprime}, Proposition~\ref{prop:chain}, Lemmas~\ref{lem:equal} and~\ref{lem:R}, and the statements of Sections~\ref{sec:cycles} and~\ref{sec:exchange} are new; Lemma~\ref{lem:ge-delete} is a consequence of standard facts, new as stated. Section~\ref{sec:reading} reads Bl\"aser and Czerner's Hypercube Game \cite[\S4.3]{bc26} in terms of Go; the reductions that make it hard are theirs \cite[Thms.~3.10, 6.17, 4.4]{bc26}, used as stated. The no-repetition semantics that private variables would use in Section~\ref{sec:standing} is that of Robson's superko versions of the Stockmeyer--Chandra games \cite{rob84}, known to us through \cite{hearn06}.

\paragraph{Organization.} Section~\ref{sec:rules} gives the rules and the decision problems, Section~\ref{sec:bc} the construction of Bl\"aser and Czerner and what changes, Sections~\ref{sec:ssk}--\ref{sec:nssk} prove Theorem~\ref{thm:main} for the three rules, Section~\ref{sec:ko} proves Theorem~\ref{thm:ko}, and Section~\ref{sec:clocks} treats clocks and the routes left open in version~1. Section~\ref{sec:reset} proves Theorem~\ref{thm:reset} and closes route (K$'$), Section~\ref{sec:pass} proves Theorem~\ref{thm:pass}, Section~\ref{sec:cycles} treats two-way edges and short capture cycles, Section~\ref{sec:exchange} forced exchanges, the reading of the Hypercube Game and where the remaining route stands, and Section~\ref{sec:open} lists open problems. Appendix~\ref{app:capture} proves Proposition~\ref{prop:capture}, Appendix~\ref{app:circuit} the circuit lemma, Appendix~\ref{app:safe} the NZ-safety of the chain's instances, Appendix~\ref{app:cycles} the case analyses of Section~\ref{sec:cycles}, and Appendix~\ref{app:checks} lists the computer checks.

\paragraph{Version~2.} Version~1 of this paper was published on November~30, 2026, as DOI \href{https://doi.org/10.5281/zenodo.24704687}{10.5281/zenodo.24704687}. Version~2 adds Theorems~\ref{thm:reset} and~\ref{thm:pass} with Sections~\ref{sec:reset} and~\ref{sec:pass}, Sections~\ref{sec:cycles} and~\ref{sec:exchange}, Appendix~\ref{app:cycles}, the corresponding computer checks in Appendix~\ref{app:checks}, and the PSK-NS/PSK-TT notation in Section~\ref{sec:rules}. It rewrites the abstract and the open problems (Section~9 in version~1, now Section~\ref{sec:open}), and updates this introduction: the end of the paragraph ``Clocks'', the paragraphs from ``Resets and passes'' to ``Reversible elements that are not kos'', and the paragraphs ``Scope'', ``Credits'' and ``Organization''. The results and proofs of version~1, in Sections~\ref{sec:rules}--\ref{sec:clocks} and Appendices~\ref{app:capture}--\ref{app:safe}, are unchanged and keep their numbers. In Sections~\ref{sec:ko} and~\ref{sec:clocks} only cross-references to the new results were added: the statements there that route (K$'$) and the game of (K1$'$) are open were replaced by references to Theorem~\ref{thm:reset}, and Section~\ref{sec:routes} is now titled ``Routes not excluded in version~1''.

\section{Rules and decision problems}\label{sec:rules}

\paragraph{Boards and plays.} The board is the $N\times N$ grid graph; a board is a map $b$ from its points to $\{\cdot,\mathrm X,\mathrm O\}$ (empty, Black, White). A \emph{play} by player $p$ at an empty point colours it $p$, removes the opponent's chains without liberties (\emph{capture}) and then $p$'s own chains without liberties (\emph{suicide}) \cite{tt,nz}. With suicide forbidden, a play after which $p$'s own chain has no liberty is illegal \cite[Rule~5]{aga91}. A \emph{pass} is always legal. A \emph{move} is a play or a pass; the players alternate, Black first. Two consecutive passes end the game. A player's \emph{area} is the number of points of her colour plus the number of empty points that reach only her colour \cite[rule~9]{tt}; Black wins iff $\mathrm{area}(\mathrm{Black})>\mathrm{area}(\mathrm{White})+\xi$, with a fixed komi $\xi$. The AGA rules count by area with ``Prisoners are ignored'' and, after a dispute that is not settled, deem ``any stones remaining on the board'' alive \cite[Rules~10,~12]{aga91}; the dead-stone agreement of real play is outside the formal game, as in \cite{bc26}, which removes ``Stones that both players agree to be dead'' \cite[p.~5]{bc26}. We write $\opp(p)$ for the opponent of $p$.

\paragraph{Repetition rules.} Consider a play by $p$ whose resulting board is $b'$.
\begin{itemize}
\item \emph{Positional superko} (PSK): illegal iff $b'$ occurred earlier in the game \cite{tt}. This is Bl\"aser and Czerner's rule, with suicide forbidden. We write PSK-NS for positional superko with suicide forbidden and PSK-TT for positional superko with suicide allowed, as in the Tromp--Taylor rules \cite{tt}.
\item \emph{AGA situational superko} (SSK): illegal iff the situation $(b',\opp(p))$, board with player to move, occurred earlier. The AGA text: ``It is illegal to play in such a way as to exactly recreate a previous full board position from the game, with the same player to move'' \cite[Rule~6]{aga91}. Passes create situations. Suicide is forbidden \cite[Rule~5]{aga91}.
\item \emph{New Zealand situational superko} (NZ): illegal iff $b'$ was the board after an earlier move (play or pass) of $p$. The New Zealand text: ``A move consists of making a play so that the resulting board position does not repeat the whole board position as it was after any of that player's previous moves or saying `pass'\,'' \cite{nz}. Suicide is allowed \cite{nz}.
\item \emph{Natural situational superko} (NSSK): illegal iff $p$ earlier created $b'$ by a play. The British Go Association's definition: ``A player may not play to recreate a board position, if they played to create it previously''; it notes that NSSK may have been intended for the AGA and New Zealand rules \cite{bga}. Suicide follows the host ruleset; we treat both settings.
\end{itemize}
All three situational rules use one bookkeeping. A \emph{record} is a set $R$ of pairs $(b,q)$, $b$ a board and $q$ a player. A play by $p$ producing $b'$ is illegal iff $(b',\opp(p))\in R$; a move by $m$ after which the board is $b$ adds $(b,\opp(m))$ to $R$, under SSK and NZ for plays and passes, under NSSK for plays only. So $(b,q)\in R$ means: under SSK, the situation $(b,q)$ occurred; under NZ, $b$ followed a move of $\opp(q)$; under NSSK, $\opp(q)$ created $b$ by a play. For a game from the empty board, the SSK record also contains the initial situation (empty board, Black), and it equals the NZ record together with that pair; the NZ record contains the pair only if White made a move after which the board was empty. Every play creates a pair not yet in the record, so a game has at most $2\cdot3^{N^2}$ plays, with at most one pass between two plays.

\begin{definition}[Decision problems]\label{def:problems}
\Prob{SSK-Win}(succinct history), \Prob{NZ-Win}(succinct history) and \Prob{NSSK-Win}(succinct history). Input: $N$; a board $p_0$; a Boolean circuit $C$ on pairs $(b,q)\in\{\cdot,\mathrm X,\mathrm O\}^{N^2}\times\{\mathrm{Black},\mathrm{White}\}$. The komi $\xi$ is fixed. Black moves first from $p_0$, and no pass precedes it. The record starts as
\[
S_0=\{(b,q):C(b,q)=1\}\cup\{(p_0,\mathrm{Black})\}
\]
and evolves by the rule of the problem (SSK with suicide forbidden; NZ with suicide allowed; NSSK with the suicide setting part of the problem). $C$ is any circuit; $S_0$ need not be the record of a legal game. Question: does Black have a strategy that ends every game with $\mathrm{area}(\mathrm{Black})>\mathrm{area}(\mathrm{White})+\xi$?
\end{definition}

The pair $(p_0,\mathrm{Black})$ says that White, the player who moved last, made $p_0$ (by a play, for NSSK). \Prob{SSK-Win}(succinct history) is Bl\"aser and Czerner's problem \cite[Def.~5.1]{bc26}, read with history $\{q:C(q)=1\}\cup\{p_0\}$, with situations in place of boards. The New Zealand and NSSK forms are readings fixed here; with $C\equiv0$ they are the position forms in which $p_0$ counts as produced by a play of the player who moved last. For Section~\ref{sec:ko} we also use the position forms: \Prob{PSK-Win}(position) has input $N$, a board $c$ and the player to move, history $\{c\}$, and either suicide setting; \Prob{SSK-Win}(position) has record $\{(c,p)\}$ for the player $p$ to move.

\section{The construction of Bl\"aser and Czerner}\label{sec:bc}

We recall what we use from \cite{bc26}, with locators in its arXiv version; nothing in this section is new.

\paragraph{The chain.} succinct TQBF $\to$ Circuit Graph Game $\to$ Hypercube Game $\to$ Static Geography $\to$ Go \cite[p.~10]{bc26}, by \cite[Thms.~3.10, 6.17, 4.4, 4.3, 4.2]{bc26}. The first three reductions are rule-free combinatorics, and we use them as stated. An instance $(n,C,v_0)$ of \emph{Static Geography} \cite[\S4.2, p.~12; Def.~6.1]{bc26} has vertex set $\{\mathrm A,\mathrm B,\mathrm C,\mathrm D\}^n$, an edge between vertices that differ in exactly one symbol along $\mathrm A\to\mathrm B$ (Black), $\mathrm B\Rightarrow\mathrm C$ (White), $\mathrm C\to\mathrm D$ (Black), $\mathrm D\Rightarrow\mathrm A$ (White), a circuit $C$ premarking vertices as visited, and a start vertex $v_0$. Black moves first, each player along edges of its colour to unvisited vertices, and a player who cannot move loses. We count $v_0$ as visited from the start, matching Go, where the starting board belongs to the history; Corollary~\ref{cor:bare} shows that the literal reading of \cite[Def.~6.1]{bc26}, under which $v_0$ ``becomes visited as the token is moved onto it'', changes the value of some instances.

\paragraph{The Go position.} Below, $n$ is the number of 4-move cycles; the board side $N$ is polynomial in $n$. The position \cite[Constrs.~5.2--5.5]{bc26} consists of $n$ \emph{4-move cycles} (Figure~\ref{fig:cycle}), two \emph{ko gadgets} (simple kos with states $0$ and $1$; a Black ko play turns $0$ into $1$, a White one $1$ into $0$), and a \emph{win condition}: a White and a Black group, ``completely surrounded, having only a single liberty in the center'' \cite[p.~15]{bc26}, extended upwards so that capturing either wins. All gadgets are separated by living walls, and filler completes the board. A \emph{configuration} is $(a_1a_2,\sigma)$ with $a_1a_2\in\{00,01,10,11\}$ the ko states and $\sigma=(c,w)$, $c\in\{\mathrm A,\mathrm B,\mathrm C,\mathrm D\}^n$ the cycle states and $w$ the win-condition state (N neutral, BW Black-win, WW White-win, others intermediate); $a_1a_2\sigma$ also names its board. A play that moves between configurations is \emph{in-space}; any other play is a \emph{deviation}. Colours of in-space plays: ko $0\to1$ Black and $1\to0$ White; cycle $\mathrm A\to\mathrm B$ and $\mathrm C\to\mathrm D$ Black, $\mathrm B\to\mathrm C$ and $\mathrm D\to\mathrm A$ White; each step of the win cycle \cite[Constr.~5.7]{bc26} has a fixed colour.

\paragraph{Parity.} With $v(\mathrm A)=v(\mathrm C)=0$, $v(\mathrm B)=v(\mathrm D)=1$ and $\mathrm{par}(c)=\sum_iv(c_i)\bmod2$ \cite[Lemma~5.9]{bc26}, every cycle play changes $\mathrm{par}$ by one. Let $c_0$ be the configuration of the Static Geography start $v_0$, and put $\pi(c)=\mathrm{Black}$ iff $\mathrm{par}(c)=\mathrm{par}(c_0)$. The marking circuit on configurations \cite[Cor.~5.10]{bc26} is
\[
C'(c,\Nn)=C(c),\qquad C'(c,\BW)=[\pi(c)=\mathrm{Black}],\qquad C'(c,\WW)=[\pi(c)=\mathrm{White}],
\]
and $C'=0$ on intermediate states: a capture of the win condition is premarked exactly when it is the capturer's turn by parity, so that ``if a player passes during a game, the opponent can then capture the win condition'' \cite[p.~19]{bc26}.

\paragraph{The setup game.} By \cite[Thm.~5.13, Cor.~5.14]{bc26} there is a sequence $\sigma_1,\dots,\sigma_k$ through all combined configurations of the cycles and the win condition, each step advancing one cycle by one state, that ends at $\sigma_k=(c_0,\Nn)$; $k$ is even. Let $L_i=01$ if $C'(\sigma_i)=1$ and $L_i=10$ otherwise. The setup game \cite[Thm.~5.11, p.~19]{bc26} builds the board $11\sigma_1$ stone by stone from the empty board, the last stone $s^*$ belonging to a living group \cite[p.~18]{bc26}, and then plays, for $i<k$,
\[
11\sigma_i\to L_i\sigma_i\to00\sigma_i\to00\sigma_{i+1}\ (i\text{ odd}),\qquad 00\sigma_i\to L_i\sigma_i\to11\sigma_i\to11\sigma_{i+1}\ (i\text{ even}),
\]
and finally $00\sigma_k\to10\sigma_k\to11\sigma_k\to01\sigma_k$. Consecutive plays of the same colour are separated by a pass of the opponent. The Go instance starts at $p_0=01\sigma_k$ with Black to move. Write $\col_i$ for the colour of the play $\sigma_i\to\sigma_{i+1}$ ($i<k$) and $\col_0$ for the colour of the last build-up stone. Bl\"aser and Czerner's history circuit $C'_{\mathrm{PSK}}$ \cite[Cor.~5.12]{bc26} accepts the build-up boards, all boards $00\sigma$ and $11\sigma$, and $L_i\sigma_i$; their Observation~4.1 \cite[p.~12]{bc26} summarizes the effect under positional superko: the kos cannot be played any more, any set of configurations of the 4-move cycles can be marked as played, and ``A player can play the win condition only if the opponent has passed in the previous move.''

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.45,every node/.style={font=\small}]
\foreach \s/\lab in {0/A,9/B,18/C,27/D}{
 \begin{scope}[shift={(\s,0)}]
  \draw[gray!60] (1,1) grid (6,3);
  \foreach \c in {1,2,3}{\bst{\c}{1}\bst{\c}{3}}
  \foreach \c in {4,5,6}{\wst{\c}{1}\wst{\c}{3}}
  \bst{1}{2}\wst{6}{2}
  \node at (-0.4,2) {\lab};
  \foreach \c/\l in {2/a,3/b,4/c,5/d}{\node[gray] at (\c,3.85) {\scriptsize$\l$};}
 \end{scope}}
\wst{2}{2}\wst{3}{2}
\bst{13}{2}
\wst{20}{2}\bst{22}{2}
\wst{29}{2}\bst{31}{2}\bst{32}{2}
\draw[->,thick] (6.7,2)--(8.0,2) node[midway,above] {\scriptsize B $c$};
\draw[->,thick] (15.7,2)--(17.0,2) node[midway,above] {\scriptsize W $a$};
\draw[->,thick] (24.7,2)--(26.0,2) node[midway,above] {\scriptsize B $d$};
\draw[->,thick] (31.5,4.4) to[out=160,in=20] node[midway,above] {\scriptsize W $b$, captures $c,d$} (3.5,4.4);
\draw[->,thick,dashed,red!70!black] (21.5,0.3) to[out=-160,in=-20] node[midway,below] {\scriptsize W $b$ in state C: two-stone suicide (suicide allowed)} (12.5,0.3);
\end{tikzpicture}
\caption{The 4-move cycle of \cite[Constr.~5.3, Fig.~9]{bc26}: interior points $a,b,c,d$ between a Black wall (left) and a White wall (right), both parts of living groups. Black's play at $c$ captures $a,b$; White's play at $b$ in state D captures $c,d$. Dashed: with suicide allowed, White's play at $b$ in state C forms the chain $\{a,b\}$ without a liberty, captures nothing (Black's $c$ keeps the liberty $d$), and is removed, which gives state B (Lemma~\ref{lem:nz}).}\label{fig:cycle}
\end{figure}

\paragraph{What changes.} Table~\ref{tab:transfer} lists the steps of \cite[\S\S4--6]{bc26} that the transfer touches.

\begin{table}[t]
\centering\small
\begin{tabular}{>{\raggedright}p{3.6cm}>{\raggedright}p{3.5cm}>{\raggedright}p{3.4cm}>{\raggedright\arraybackslash}p{3.6cm}}
\toprule
step of \cite{bc26} & AGA (SSK) & New Zealand & NSSK\\
\midrule
Def.~5.1, instance & circuit on pairs & same & same\\
Constr.~5.2, ko gadget & unchanged & unchanged & unchanged\\
Constr.~5.3, 4-move cycle & unchanged & extra White move C$\Rightarrow$B (Lemma~\ref{lem:nz}) & unchanged (suicide off); as NZ (on)\\
Constrs.~5.4, 5.5, win condition, filler & filler with single-point eyes, larger win groups (Prop.~\ref{prop:capture}) & same; self-suicide of a win group loses & same as NZ when suicide is allowed; four kos for reachability\\
Thm.~5.6, capture wins & reproved for area as it stands (Prop.~\ref{prop:capture}) & same & same\\
Lemma~5.9, parity & player to move is a function of the board (Lemma~\ref{lem:parity}) & same & same\\
Cor.~5.10, passes punished & situations marked (Lemma~\ref{lem:record}) & same; single-stone suicide acts as a pass & same\\
Thm.~5.11, writer & legal with passes; exact record (Lemmas~\ref{lem:legal}, \ref{lem:record}) & same & fails (Lemma~\ref{lem:nssk}); four-ko writer (Lemma~\ref{lem:writer4})\\
Cor.~5.12, setup circuit & $\Css$ (Lemma~\ref{lem:circuit}) & $\Cnz$ & $\Cboth$ or four-ko circuit\\
Obs.~4.1 & Lemma~\ref{lem:obs} & Lemma~\ref{lem:obs} & Lemmas~\ref{lem:nssk}(b), \ref{lem:writer4}\\
Thm.~4.2, Static Geography to Go & Lemma~\ref{lem:sg} & fails in general; holds on NZ-safe instances (Lemma~\ref{lem:nz}) & as AGA\\
Chain, \S\S6.2--6.4 & unchanged & its instances are NZ-safe & unchanged\\
Membership, p.~34 & count situations & count per-player boards & count per-player boards\\
\bottomrule
\end{tabular}
\caption{The steps of Bl\"aser and Czerner's proof under the three situational rules.}\label{tab:transfer}
\end{table}

\section{AGA situational superko and New Zealand rules: the setup and its record}\label{sec:ssk}

\begin{lemma}[Legality of the setup]\label{lem:legal}
Fix a sequence of plays and passes from the empty board, each play legal under the basic rules of a suicide setting, with no two passes in a row, in which no play recreates an earlier board. Then every play is legal under SSK, NZ and NSSK with that suicide setting. The setup game of Section~\ref{sec:bc} is such a sequence.
\end{lemma}

\begin{proof}
Each of the three rules bans a play only if its resulting board occurred earlier. The setup's boards are pairwise distinct. The build-up boards are distinct prefixes of $11\sigma_1$; no build-up play captures or is a suicide, because every partial string has a liberty (an unplaced neighbour of the same colour, or its final liberty); and all build-up boards lack $s^*$. The configuration boards are distinct configurations, each visited once. In the paths of the setup the two ko plays at each configuration have the same colour ($11\to01\to00$ and $11\to10\to00$ are White's, $00\to01\to11$ and $00\to10\to11$ Black's), so a pass sits between them; Bl\"aser and Czerner do not mention these passes, and under positional superko they are harmless. A pass is inserted only between two plays, so no two passes are consecutive.
\end{proof}

\begin{lemma}[The record of the setup]\label{lem:record}
Besides the build-up situations, the SSK record of the setup game consists exactly of:
\begin{itemize}
\item[(a)] for $i<k$: $(L_i\sigma_i,\mathrm{Black})$ and $(L_i\sigma_i,\mathrm{White})$; the other middle layer of $\sigma_i$ does not occur;
\item[(b)] for all $i\le k$: $(00\sigma_i,\mathrm{Black})$ and $(11\sigma_i,\mathrm{White})$;
\item[(c)] $(00\sigma_i,\mathrm{White})$ iff ($i$ odd, $i<k$, $\col_i=\mathrm{White}$) or ($i$ even, $\col_{i-1}=\mathrm{Black}$);
\item[(d)] $(11\sigma_i,\mathrm{Black})$ iff ($i$ odd, $\col_{i-1}=\mathrm{White}$) or ($i$ even, $i<k$, $\col_i=\mathrm{Black}$);
\item[(e)] for $\sigma_k$ besides (b): $(10\sigma_k,\mathrm{Black})$, $(10\sigma_k,\mathrm{White})$ and $(01\sigma_k,\mathrm{Black})$.
\end{itemize}
The NZ record of the setup game is the same set without the pair (empty board, Black).
\end{lemma}

\begin{proof}
A play of colour $p$ into $b$ records $(b,\opp(p))$, and a pass by $q$ at $b$ records $(b,\opp(q))$. If $b$ is left by a play of colour $q'$, then $q'$ was to move at $b$, so $(b,q')$ is recorded: by the play that entered $b$, or, if that play also had colour $q'$, by the opponent's pass in between. Hence the situations of a board $b$ of the setup are $\opp(\text{colour entering }b)$ and $\text{colour leaving }b$. For odd $i<k$, $11\sigma_i$ is entered by $\col_{i-1}$ (a step, or the build-up for $i=1$) and left by White; $L_i\sigma_i$ is entered and left by White; $00\sigma_i$ is entered by White and left by $\col_i$. For even $i<k$, $00\sigma_i$ is entered by $\col_{i-1}$ and left by Black; $L_i\sigma_i$ is entered and left by Black; $11\sigma_i$ is entered by Black and left by $\col_i$. For $i=k$ ($k$ even), $00\sigma_k$ is entered by $\col_{k-1}$ and left by Black; $10\sigma_k$ is entered and left by Black; $11\sigma_k$ is entered by Black and left by White; $01\sigma_k$ is entered by White and is the final board, with Black to move. Reading off gives (a)--(e). For the NZ record: in the setup the pairs of the two records are those of the moves, except that SSK also counts the initial situation (empty board, Black), and no White move of the setup leaves the empty board.
\end{proof}

\begin{lemma}[Exact circuit]\label{lem:circuit}
Let $\Css(b,q)=1$ iff $(b,q)$ is a build-up situation, or $b$ parses as a configuration $a_1a_2\sigma$ and $(a_1a_2,q)$ is listed in Lemma~\ref{lem:record} at the index $i$ of $\sigma$. Then $\Css$ is computed by a circuit of size polynomial in $n$, constructible in polynomial time from $C$. Let $\Cnz$ be $\Css$ with the pair (empty board, Black) removed.
\end{lemma}

The proof (Appendix~\ref{app:circuit}) computes the index of $\sigma$ in the sequence of \cite[Thm.~5.13]{bc26} and the colours $\col_{i-1}$, $\col_i$ from $\sigma$ alone. By Lemma~\ref{lem:record}, $\Css\cup\{(p_0,\mathrm{Black})\}$ and $\Cnz\cup\{(p_0,\mathrm{Black})\}$ are the exact SSK and NZ records of the setup game. The pair (empty board, Black) is inert in play: a play recreates the empty board with Black to move only as a White whole-board suicide, and the living walls are never removed. For hardness alone one may also take $\Cboth(b,q)=C'_{\mathrm{PSK}}(b)$, Bl\"aser and Czerner's circuit for both players: every proof below works with it unchanged, since it contains every pair the proofs use (Lemma~\ref{lem:record}(a),(b)), and the pairs it adds are pairs of boards in their positional history.

\begin{lemma}[Parity fixes the player to move]\label{lem:parity}
Consider a game from $01\sigma_k$ with Black to move. As long as no pass has occurred and every play has been a cycle play inside the configuration space (layer $01$, $w=\Nn$), the player to move at the board $01(c,\Nn)$ is $\pi(c)$. Consequently each such board occurs in the game with only one player to move, and a cycle play into an already visited $01(c',\Nn)$ is illegal under SSK, NZ and NSSK.
\end{lemma}

\begin{proof}
At the start $c=c_0$ and Black moves. Each cycle play changes one $v(c_i)$ by one and passes the move, so the parity and the mover change together. The board $01(c',\Nn)$ is always reached by a play of $\opp(\pi(c'))$, so its earlier visit recorded $(01(c',\Nn),\pi(c'))$, which is the pair a new play into it would create under each of the three rules.
\end{proof}

\begin{lemma}[Observation~4.1 of \cite{bc26} under SSK and NZ]\label{lem:obs}
Let the record be that of the setup (Lemma~\ref{lem:record}) or $\Cboth$. At a board $01(c,\Nn)$ reached as in Lemma~\ref{lem:parity}, with $p=\pi(c)$ to move:
\begin{itemize}
\item[(1)] \emph{Kos frozen.} Black's only in-space ko play (ko $1$, $0\to1$) creates $(11(c,\Nn),\mathrm{White})$, and White's only one (ko $2$, $1\to0$) creates $(00(c,\Nn),\mathrm{Black})$. Both pairs are recorded (Lemma~\ref{lem:record}(b)), so both plays are illegal. The other ko plays fill a ko point and leave the configuration space.
\item[(2)] \emph{Premarking.} A cycle play to $c'$ is legal iff $C(c')=0$ and $c'$ has not been visited in the game. If $C(c')=1$, then $01(c',\Nn)$ is recorded with both players to move (Lemma~\ref{lem:record}(a)). If $C(c')=0$ and $c'\neq c_0$, the board $01(c',\Nn)$ never occurred in the setup, since $(c',\Nn)$ used layer $10$; $c_0$ is visited at the start. Repeats inside the game are illegal by Lemma~\ref{lem:parity}.
\item[(3)] \emph{Capture only after a pass.} A capture of the win condition by $p$ creates $01(c,p\text{-win})$ with $\opp(p)$ to move. Since $\pi(c)=p$, $C'(c,p\text{-win})=1$, and that board is recorded with both players: illegal. If instead $q$ passed at $01(c,\Nn)$ with $\pi(c)=q$ (or, under NZ, made a single-stone suicide, which leaves the board unchanged and passes the move), then $\opp(q)$ may capture: $C'(c,\opp(q)\text{-win})=0$, so that board occurred neither in the setup nor in the game.
\item[(4)] \emph{Deviations.} Any other play by $p$ produces a board outside the configuration space that never occurred: it is not a build-up board, since it contains $s^*$, which no single play removes from a two-eyed group. The opponent then captures the win condition. The win gadget is untouched unless the deviation was in it, and with suicide forbidden the only plays in its lower part are the two captures. The resulting board is again new, hence legal under every rule. Under NZ, and under NSSK with suicide allowed, a player may also suicide its own win group; then the opponent plays as in Proposition~\ref{prop:capture}, which covers this case.
\end{itemize}
\end{lemma}

\begin{proof}
Each item is proved in its statement from Lemmas~\ref{lem:record} and~\ref{lem:parity}. Item (4) is Bl\"aser and Czerner's argument \cite[p.~23]{bc26}; it uses only the novelty of boards, so it holds under every rule.
\end{proof}

\begin{proposition}[Capture wins, scored as the board stands]\label{prop:capture}
Let the position have $n$ 4-move cycles and $K$ ko gadgets ($K=2$ here, $K=4$ in Lemma~\ref{lem:writer4}), and fix Bl\"aser and Czerner's filler \cite[Constr.~5.5]{bc26} (the free space that completes the board) as two-eyed groups whose eyes are single points, with Black's and White's filler area (stones and eyes) differing by at most one point, so that every empty point outside the gadget interiors and the win groups is a single-point eye. Let $\Delta_f$ be the absolute difference of Black's and White's area, as the board stands, on the points outside the gadget interiors and the two win groups; then $\Delta_f\le1$. Let each win group have more than $4(n+K)+2+|\xi|+\Delta_f$ stones. In a game of Lemma~\ref{lem:sg} or of Lemma~\ref{lem:writer4} (start $01\sigma_k$, resp.\ $g\sigma_k$; record from $\Css$, $\Cnz$, $\Cboth$ or the four-ko record), if a player $X$ captures the opponent's win group, or (suicide allowed) the opponent suicides its own win group, then $X$ has a strategy that wins under SSK, NZ and NSSK.
\end{proposition}

The proof is in Appendix~\ref{app:capture}. The capturer joins its capture stone to its living chain within two moves, after which every point of the captured region is next to that chain; it then fills a liberty of every invading chain, each such play creating a board that never occurred, so the invader gets no eye, seki or ko. The filler condition can be met with balanced strips; the walls of \cite[Fig.~7a]{bc26} already have both properties.

\begin{lemma}[Theorem~4.2 of \cite{bc26} under SSK]\label{lem:sg}
For a Static Geography instance $(n,C,v_0)$, let the Go instance be Bl\"aser and Czerner's position with the filler of Proposition~\ref{prop:capture}, $p_0=01\sigma_k$, and history circuit $\Css$ (or $\Cboth$). Black wins Static Geography iff Black has a winning strategy in the SSK game. The same holds under NZ, with $\Cnz$, for NZ-safe instances (Definition~\ref{def:safe}).
\end{lemma}

\begin{proof}
($\Rightarrow$) Black follows a winning Static Geography strategy by the corresponding cycle plays. By Lemma~\ref{lem:obs}(2) these are exactly the legal in-space plays, and the visited set of Static Geography equals the set of recorded or visited boards $01(\cdot,\Nn)$. While White answers with cycle plays the game mirrors Static Geography. If White passes, makes a single-stone suicide (NZ) or deviates, Black captures the win condition (Lemma~\ref{lem:obs}(3),(4)) and wins by Proposition~\ref{prop:capture}. White's ko plays and captures are illegal (Lemma~\ref{lem:obs}(1),(3)). When White has no Static Geography move left, White has no legal in-space play and must pass or deviate, and Black captures. Black never passes, so two consecutive passes never end the game first. ($\Leftarrow$) Symmetric, with colours exchanged: White follows its winning strategy, Black cannot capture while $\pi(c)=\mathrm{Black}$, and any pass or deviation by Black lets White capture. Static Geography is finite and has no draws, so exactly one side wins both games.
\end{proof}

\begin{lemma}[Membership]\label{lem:member}
\Prob{SSK-Win}, \Prob{NZ-Win} and \Prob{NSSK-Win}(succinct history), in either suicide setting, are in $\EXPSPACE$.
\end{lemma}

\begin{proof}
Under SSK every play creates a new situation; under NZ (NSSK) every play by $p$ creates a board not produced by $p$'s earlier moves (plays). So a game has at most $2\cdot3^{N^2}$ plays, and since passes are never consecutive before the end, at most $4\cdot3^{N^2}+2$ moves. Bl\"aser and Czerner's membership argument \cite[p.~34]{bc26} carries over: the moves of the two players become alternating quantifier blocks of an exponential-size QBF, and a polynomial-time verifier checks each play against the basic rules (with the suicide setting), against the pairs created so far in the game (with passes for SSK and NZ, and the start pair $(p_0,\mathrm{Black})$), and against $C$ on the pair $(b',\opp(\text{mover}))$, and then scores. An illegal move counted as a loss gives the same outcomes as an unavailable one, since a pass is always legal. TQBF is in $\PSPACE$, so the problem is in $\EXPSPACE$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
Membership is Lemma~\ref{lem:member}. Hardness: the chain to Static Geography \cite{bc26}, then Lemma~\ref{lem:sg} with the circuit $\Css$ of Lemma~\ref{lem:circuit}, computed in polynomial time from $C$ through $C'$. Reachability: $p_0=01\sigma_k$ and $S_0=\Css\cup\{(p_0,\mathrm{Black})\}$ are the final board and the situation record of the setup game, which is SSK-legal from the empty board (Lemmas~\ref{lem:legal} and~\ref{lem:record}).
\end{proof}

\section{New Zealand rules: a suicide shortcut}\label{sec:nz}

\begin{definition}\label{def:safe}
A Static Geography instance is \emph{NZ-safe} if for every unmarked vertex $v$ with $\pi(v)=\mathrm{White}$ and every coordinate $i$ with $v_i=\mathrm C$, the vertex $v[i:=\mathrm B]$ is premarked.
\end{definition}

\begin{lemma}\label{lem:nz}
\begin{itemize}
\item[(a)] With suicide allowed, the 4-move cycle has exactly one in-gadget transition besides the four intended ones: White's play at the point $b$ of the move $\mathrm D\to\mathrm A$, made in state C, is a two-stone suicide that returns the gadget to state B (Figure~\ref{fig:cycle}). It is not a repetition under NZ or SSK when White never produced that board, so in the game it adds White edges $\mathrm C\Rightarrow\mathrm B$ to Static Geography. The ko gadget has no such transition; the win gadget adds only the self-suicide of a win group, a losing deviation (Lemma~\ref{lem:obs}(4), Proposition~\ref{prop:capture}). Single-stone suicides leave the board unchanged and pass the move; they are handled like passes.
\item[(b)] Theorem~4.2 of \cite{bc26} fails under NZ for general Static Geography instances. For $n=2$, $v_0=\mathrm{AA}$ and premarked set $\{\mathrm{AB},\mathrm{BC},\mathrm{BD},\mathrm{DA},\mathrm{DD}\}$, Static Geography is a Black win, while the NZ game is a White win.
\item[(c)] For NZ-safe instances the extra edges are never usable, and Lemma~\ref{lem:sg} holds under NZ.
\item[(d)] Every Static Geography instance produced by \cite[Constr.~6.8]{bc26} from a Hypercube Game instance whose start vertex has player B is NZ-safe. The instances of the reduction chain are of this form.
\end{itemize}
\end{lemma}

\begin{proof}
(a) In state C the White stone $a$ has the single liberty $b$, and the Black stone $c$ has the liberties $b$ and $d$. White's play at $b$ joins $a$ into a chain whose other neighbours are Black wall stones and $c$; it captures nothing, since $c$ keeps the liberty $d$, and has no liberty, so it is removed, leaving $\cdot\,\cdot\,\mathrm X\,\cdot$, which is state B. An exhaustive enumeration of the local plays of both colours, with the walls held fixed, shows that this is the only unintended in-gadget transition of the cycle, that the ko gadget has none, and that in the lower part of the win gadget the only other plays are the two captures and, with suicide allowed, the self-suicide of a win group (Appendix~\ref{app:checks}). The extra move raises $v$ in its coordinate from $0$ to $1$, so it respects parity and behaves as a White edge of Static Geography into the vertex $c[i:=\mathrm B]$.

(b) In Static Geography Black's moves are forced along $\mathrm{AA}\to\mathrm{BA}$ (since $\mathrm{AB}$ is premarked), White's along $\mathrm{BA}\Rightarrow\mathrm{CA}$, Black's along $\mathrm{CA}\to\mathrm{CB}$ (since $\mathrm{DA}$ is premarked), and White's along $\mathrm{CB}\Rightarrow\mathrm{CC}$. Black then plays $\mathrm{CC}\to\mathrm{DC}$, White's only move is $\mathrm{DC}\Rightarrow\mathrm{AC}$, Black's only move is $\mathrm{AC}\to\mathrm{AD}$ ($\mathrm{BC}$ is premarked), and White's only candidate $\mathrm{AD}\Rightarrow\mathrm{AA}$ returns to the visited start: White is stuck. In the NZ game White plays instead, at $\mathrm{CB}$, the suicide $\mathrm C\Rightarrow\mathrm B$ in the first cycle, to the unmarked $\mathrm{BB}$. Both coordinates are in state B, so Black has no cycle play, and since $\pi(\mathrm{BB})=\mathrm{Black}$, Black's capture of the win condition is premarked: Black must pass or deviate, and White captures.

(c) A White extra edge from an unmarked $v$ with $\pi(v)=\mathrm{White}$ leads to $v[i:=\mathrm B]$, which is premarked and hence recorded with both players to move (Lemma~\ref{lem:record}(a)), so the play is illegal; a target visited in the game is banned by Lemma~\ref{lem:parity}. So the NZ game from $01\sigma_k$ has exactly the moves used in the proof of Lemma~\ref{lem:sg}, plus single-stone suicides, which act as passes.

(d) is a case check against the paths of \cite[Constr.~6.8, Tables~1--3]{bc26}, in Appendix~\ref{app:safe}. The chain's instances satisfy the hypothesis: \cite[Constr.~6.14]{bc26} sets the Hypercube start to an edge-index vertex, and ``all such vertices have Black as the current player'' \cite[p.~30]{bc26}; the proof of \cite[Thm.~4.3]{bc26} needs it too, since there ``the player specified as current in the Hypercube Game vertex'' makes the first move, while the Go game starts with Black.
\end{proof}

\begin{remark}[No small repair of the gadget]\label{rem:repair}
Exhaustive searches found no 4-move cycle whose only in-gadget transitions under suicide-allowed play are the four intended ones: corridor interiors $1\times4$ to $1\times6$ with equal top and bottom frames, and interiors $1\times5$, $2\times2$ and $2\times3$ with every colouring of the surrounding frame (frame stones never captured). The $2\times2$ and $2\times3$ interiors have no 4-move cycle of non-suicide plays at all. The capture pattern of the gadget forces the shortcut: Black captures two stones at $u$ and later plays $x$; White plays $a$ and later captures two at $z$; Black's capture at $u$ removes $a$ and $z$, and White's at $z$ removes $u$ and $x$. In state A the White stones $a,z$ have the single liberty $u$; $a$ and $z$ are adjacent; $x$ is adjacent to $u$ (otherwise, after the capture at $z$, $x$ would be a second liberty of $\{a,z\}$). So in state C, White's early play at $z$ joins $a$ and $z$ with no liberty, while Black's $u$ keeps the liberty $x$: nothing is captured, and the two-stone suicide returns to state B.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Membership is Lemma~\ref{lem:member}. Hardness: as for (a), with Lemma~\ref{lem:nz}(c),(d) in place of the general Theorem~4.2 and the circuit $\Cnz$. Reachability: $p_0=01\sigma_k$ and $S_0=\Cnz\cup\{(p_0,\mathrm{Black})\}$ are the final board and the exact NZ record of the setup game, which is NZ-legal from the empty board and makes no suicide (Lemmas~\ref{lem:legal} and~\ref{lem:record}).
\end{proof}

\section{Natural situational superko: a four-ko history writer}\label{sec:nssk}

\begin{lemma}\label{lem:nssk}
\begin{itemize}
\item[(a)] The setup of \cite{bc26} does not work under NSSK. Passes record nothing, so a middle-layer board $L_i\sigma_i$ is recorded only as created by the colour of its two ko plays (White for odd $i$, Black for even $i$), and $00\sigma$, $11\sigma$ only for the colour of the play that created them. A premark of $c'$ needs the pair ``created by $\opp(\pi(c'))$'', the player who moves into $c'$, which holds for only part of the configurations; on a real board, after the setup, a cycle play into a premarked board is legal under NSSK.
\item[(b)] With $\Cboth$, Lemmas~\ref{lem:parity}, \ref{lem:obs} and~\ref{lem:sg} and Proposition~\ref{prop:capture} hold verbatim under NSSK, with ``created by'' in place of ``situation'': the ko targets and the premarked and blocked capture boards are recorded for both creators; in passless in-space play each $01(c,\Nn)$ is created only by $\opp(\pi(c))$; after a pass the capture board is unrecorded; deviations create new boards. With suicide allowed, the extra edges and single-stone suicides are handled as in Section~\ref{sec:nz}. So \Prob{NSSK-Win}(succinct history) is $\EXPSPACE$-hard in both suicide settings.
\item[(c)] (A remark not used for Theorem~\ref{thm:main}.) Call a writer of the kind of \cite[Thm.~5.11]{bc26}, with $K$ kos, a schedule that at each $\sigma$ walks through the ko layers and then makes the step to the next configuration in some layer. Under NSSK it must create $((g+e_j)\sigma,\text{by Black})$ for $g_j=0$ and $((g-e_j)\sigma,\text{by White})$ for $g_j=1$ (kos frozen at the game layer $g$), and $(g\sigma,\text{by }m)$ exactly for the marked $\sigma$, $m$ the player who moves into $g\sigma$ in the game. For $K=2$ the game layer is $01$ up to swapping the kos, and for $K=3$ it is $001$ or $011$ up to permuting them. For $K=2$ no layer rule of the searched forms exists, and for $K=3$ none exists either, although every sampled sequence of requirements admits a schedule.
\end{itemize}
\end{lemma}

\begin{proof}
(a) and (b) are proved in the statement; Appendix~\ref{app:checks} lists the computer checks. (c) \emph{Game layer.} $g=0^K$ is impossible. From $0^K$ every ko play is Black's and creates a pair $((g+e_j)\sigma,\text{Black})$; each is created at most once and all $K$ are needed, so the walk leaves $g$ by ko plays exactly $K$ times. It enters $g$ by ko plays only with White, creating $(g\sigma,\text{White})$, so at most once. Counting the visits to $g$, $K+[\text{the step out of }\sigma\text{ leaves from }g]=(\text{ko entries into }g)+[\text{the step into }\sigma\text{ arrives in }g]\le2$. For $K\ge3$ this fails. For $K=2$ it forces the arrival in $g$ and one White entry, so $(g\sigma,x)$ and $(g\sigma,\text{White})$ are both created, $x$ the colour of the arriving step: $x=\text{White}$ repeats a pair, and $x=\text{Black}$ creates $(g\sigma,m)$ for both $m$, which an unmarked $\sigma$ forbids. $g=1^K$ is the colour mirror.

\emph{Search.} A walk creates each of the $2^{K+1}$ pairs (layer, colour) at most once and the arrival pair is already used, so it has at most $7$ plays for $K=2$ and $15$ for $K=3$; walks were searched up to $9$ and $16$ plays. The rule forms searched give the layer of each step as a function of its colour; for $K=2$ also of its colour and the requirements at both ends; for $K=3$ also of its colour and the requirement at its target, or of its colour and the requirement at its source. For $K=2$ no rule of these forms exists; the best colour rule (Black steps in layer $00$, White steps in $11$) fails exactly when the colours $x,y$ of the steps into and out of $\sigma$ differ and (marked, $m$) is (yes, $y$) or (no, $x$), and $136$ of $20000$ random sequences of (requirement, colour) admit no schedule even with full lookahead. For $K=3$ every one of $3000$ sampled sequences admits a schedule, but no rule of these forms exists. Rules that read more context are not excluded.
\end{proof}

\begin{lemma}[A four-ko NSSK history writer]\label{lem:writer4}
Change \cite[Constr.~5.5]{bc26} to four ko gadgets and win groups of more than $4(n+4)+2+|\xi|+\Delta_f$ stones (Proposition~\ref{prop:capture} with $K=4$). Take the game layer $g=0011$, so that the in-space ko plays from $g$ are Black's on kos $1,2$ and White's on kos $3,4$. Black steps between configurations are played in the ko layer $F[\mathrm B]=0001$, White steps in $F[\mathrm W]=0101$. The build-up ends on $0001\sigma_1$ with a Black stone $s^*$ of a living group. At $\sigma_i$, $i<k$, play the walk of Table~\ref{tab:walks} for $(x,y,\text{marked},m)$, where $x$ and $y$ are the colours of the steps into and out of $\sigma_i$ ($x=\mathrm B$ for $i=1$), marked $=C'(\sigma_i)$, and $m=\opp(\pi(c))$ for $\sigma_i=(c,\Nn)$, $m=\mathrm B$ for $(c,\BW)$, $m=\mathrm W$ for $(c,\WW)$, and (marked, $m$) $=$ (no, B) on intermediate states; then the step to $\sigma_{i+1}$. At $\sigma_k$ play the final walk, which ends with White's play into $g\sigma_k$. Insert a pass between two plays of the same colour. Then:
\begin{itemize}
\item[(i)] the game is legal under NSSK, with suicide forbidden and allowed;
\item[(ii)] every walk creates $(1011,\mathrm B)$, $(0111,\mathrm B)$, $(0001,\mathrm W)$ and $(0010,\mathrm W)$, and creates $(0011,m)$ iff $\sigma$ is marked (pairs of a layer and the colour of the play that created it);
\item[(iii)] membership of $(b,q)$ in the NSSK record of the game is decided by a polynomial-size circuit, constructible in polynomial time;
\item[(iv)] the analogues of Lemmas~\ref{lem:obs} and~\ref{lem:sg} hold for this record and start $g\sigma_k$, with suicide forbidden and, on the chain's instances, with suicide allowed.
\end{itemize}
\end{lemma}

\begin{table}[t]
\centering\small
\begin{tabular}{cccl}
\toprule
$x$ & $y$ & marked, $m$ & walk (layer entered, colour of the ko play)\\
\midrule
B & B & yes & 1001B 1011B 0011W 0111B 0110W 0010W 0011B 0001W\\
B & B & no, B & 1001B 1011B 0011W 0010W 0110B 0111B 0101W 0001W\\
B & B & no, W & 1001B 1011B 1010W 0010W 0110B 0111B 0101W 0001W\\
B & W & yes & 1001B 0001W 0011B 1011B 0011W 0010W 0110B 0111B 0101W\\
B & W & no, B & 1001B 1011B 0011W 0010W 0110B 0111B 0101W 0001W 0101B\\
B & W & no, W & 1001B 0001W 0011B 1011B 1010W 0010W 0110B 0111B 0101W\\
W & B & yes & 0111B 0011W 1011B 1010W 0010W 0011B 0001W\\
W & B & no, B & 0111B 0011W 0010W 1010B 1011B 1001W 0001W\\
W & B & no, W & 0111B 0110W 0010W 1010B 1011B 1001W 0001W\\
W & W & yes & 0111B 0011W 1011B 1010W 0010W 0011B 0001W 0101B\\
W & W & no, B & 0111B 0011W 0010W 1010B 1011B 1001W 0001W 0101B\\
W & W & no, W & 0111B 0110W 0010W 1010B 1011B 1001W 0001W 0101B\\
\multicolumn{3}{c}{final, $x=\mathrm B$} & 1001B 0001W 0101B 0111B 0110W 0010W 1010B 1011B 0011W\\
\multicolumn{3}{c}{final, $x=\mathrm W$} & 0001W 1001B 1011B 1010W 0010W 0110B 0111B 0011W\\
\bottomrule
\end{tabular}
\caption{The walks of Lemma~\ref{lem:writer4}. Each walk starts in the layer $F[x]$ in which the step into $\sigma$ arrived and ends in $F[y]$ (final walks: in $g=0011$); ``yes'' rows serve both values of $m$. Found by exhaustive search among walks of at most $9$ ko plays.}\label{tab:walks}
\end{table}

\begin{proof}
(i) Inside each $\sigma$ no pair (layer, colour) repeats and none equals the arrival pair $(F[x],x)$, which is checked row by row; boards of different configurations differ; build-up boards lack $s^*$; no two passes are consecutive. So no play recreates a board its mover created by a play, and the setup makes no suicide. (ii) is read off Table~\ref{tab:walks}; the final walks never create $(g,\mathrm B)$, and they create $(g,\mathrm W)$, so $p_0=g\sigma_k$ is recorded as created by White, matching $(p_0,\mathrm{Black})\in S_0$. (iii) The build-up pairs $(b_t,\opp(\text{colour of play }t))$ are polynomially many and hard-wired; a configuration board is parsed, the index of $\sigma$ and the colours $x,y$ are computed as in Lemma~\ref{lem:circuit}, the requirement and $m$ follow from $C'$ and $\pi$, and the table is looked up. (iv) By (ii), the in-space ko plays from $g\sigma$ create recorded pairs, a premarked $01$-analogue $g(c',\Nn)$ is recorded as created by the player who moves into it, and an unmarked one is not; so Lemma~\ref{lem:obs} holds with ``created by'' in place of ``situation'', and Lemmas~\ref{lem:parity}, \ref{lem:sg} and Proposition~\ref{prop:capture} are unchanged. With suicide allowed, the extra White edges $c\Rightarrow c[i:=\mathrm B]$ of Lemma~\ref{lem:nz}(a) also need Lemma~\ref{lem:nz}(c),(d): on the chain's instances their target $(c[i:=\mathrm B],\Nn)$ is premarked, and the move into it raises $v(c_i)$ from $0$ to $1$, so $\pi(c[i:=\mathrm B])=\mathrm{Black}$ and $m=\mathrm{White}$; by (ii) the walk at that configuration created $(g\sigma,\mathrm W)$, so White's suicide into it is illegal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(c)]
Membership is Lemma~\ref{lem:member}. Hardness with Bl\"aser and Czerner's two kos is Lemma~\ref{lem:nssk}(b), with the circuit $\Cboth$, which need not be the record of a legal game. With four kos, the final board $g\sigma_k$ and the circuit of Lemma~\ref{lem:writer4}(iii) together with $(g\sigma_k,\mathrm{Black})$ form the exact NSSK record of the legal game of Lemma~\ref{lem:writer4}(i), and Lemma~\ref{lem:writer4}(iv) gives the reduction from the chain's Static Geography instances.
\end{proof}

\paragraph{Reachability, in sum.} Under AGA and New Zealand rules, Bl\"aser and Czerner's own setup game, with the passes it needs, is legal, and its record is exactly what the reduction needs; what changes is the circuit, which must decide pairs, and whose pairs on the layers $00$ and $11$ depend on the colours of the neighbouring steps. Under natural situational superko their setup game is legal (Lemma~\ref{lem:legal}) but its record does not enforce the premarking or freeze the kos; with four kos and the writer of Lemma~\ref{lem:writer4} the hard instances are again the final board and the exact record of a legal game from the empty board.

\section{All-ko superko games are in PSPACE}\label{sec:ko}

A \emph{simple ko} is a local shape with two states, $1$ (White holds) and $0$ (Black holds), in which the non-holder can always capture a single stone, which flips the state.

\begin{definition}[Ko game]\label{def:kogame}
Data: $n$; a start vector $S_0\in\{0,1\}^n$; the first mover (White, without loss of generality); a predicate $E(S)$ on vectors (``the player to move at $S$ has an exit that wins''). White moves by changing one coordinate $0\to1$, Black by changing one coordinate $1\to0$; the players alternate strictly; a move to a vector that occurred earlier ($S_0$ included) is illegal; a player to move at $S$ with $E(S)$ may exit and win; a player with no legal move and no exit loses.
\end{definition}

\begin{definition}[Tight ko family]\label{def:tight}
A family of Go positions (history $\{c\}$) is a \emph{tight ko family} if each position comes with $n$ disjoint simple kos and a ko game such that Black wins the Go position iff Black wins the ko game, where $S$ is the vector of ko states and $E(S)$ says that the player to move at ko vector $S$ has a move outside the kos, or a pass, after which he wins. Tightness is the hypothesis that makes this well defined:
\begin{itemize}
\item[(T)] whether a pass or a non-ko move at $S$ wins for its maker depends only on $S$, not on the set of positions visited so far.
\end{itemize}
\end{definition}

(T) holds for a non-ko move when that move is irreversible: a stone that is never captured, or a capture of a group that cannot be rebuilt, makes every later position differ from every earlier one, so the visited set no longer matters. For a pass (T) needs its own reason, since a pass leaves the position unchanged and the opponent may continue the ko phase under the same history; it holds, for example, when the opponent's punishing reply to the pass is irreversible. Robson-type constructions, in which the variables are kos and the rest of the play is an irreversible race of Lichtenstein--Sipser type, are of this form whenever passing during the ko phase loses; we make no claim about Robson's actual positions beyond this conditional.

\begin{lemma}[Two layers]\label{lem:layers}
In a ko game every vector reached has Hamming weight $|S_0|$ when White is to move and $|S_0|+1$ when Black is to move. Hence a vector occurs with only one player to move, and positional and situational superko give the same game.
\end{lemma}

\begin{proof}
White raises the weight by one, Black lowers it by one, and they alternate.
\end{proof}

\begin{lemma}[Undirected Vertex Geography]\label{lem:uvg}
Let $G$ be the graph whose vertices are the vectors of weight $w=|S_0|$ and $w+1$, with an edge $\{S,S+e_i\}$ for every $S$ of weight $w$ and every $i$ with $S_i=0$, together with one pendant vertex $x_S$ joined to $S$ for every $S$ with $E(S)$. The ko game from $S_0$ is Undirected Vertex Geography on $G$ from $S_0$: a token is moved along edges to unvisited vertices, the start vertex counting as visited, and the player who cannot move loses.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:layers} the mover at a vertex of weight $w$ is White, and his ko moves are exactly the edges to weight $w+1$; symmetrically for Black. Every ko capture is available to the non-holder in both directions, so the edge set is undirected. An exit at $S$ is the move to $x_S$, after which the opponent has no unvisited neighbour. A move that is bad because the opponent then has a winning exit is the move into a vertex with a pendant, so it needs no separate rule.
\end{proof}

\begin{inp}[{Fraenkel, Scheinerman and Ullman \cite{fsu93}, as printed in \cite[Thm.~B.1]{bft21}}]\label{inp:fsu}
``For any undirected graph $G=(V,E)$ and $s\in V$ satisfying $E\neq\emptyset$, Undirected Geography at $(G,s)$ is a winnable position if and only if $s$ is in every maximum matching of $G$.''
\end{inp}

The game of \cite{bft21} is vertex geography in normal play, the vertex the token leaves being removed, and ``winnable'' means that the player to move has a winning strategy. Equivalently, the first player wins from $v$ iff $\nu(G-v)<\nu(G)$, $\nu$ the maximum matching size. Demaine and Hearn report only that Fraenkel, Scheinerman and Ullman solve Undirected Vertex Geography in polynomial time \cite[\S4.2]{dh09}; on a graph with $2^{n+1}$ vertices that gives $\EXPTIME$, so the $\PSPACE$ bound needs the criterion itself. We include a proof, valid for every finite graph.

\begin{proof}
Let $M$ be a maximum matching. (a) If $M$ misses $v$, the second player answers every move to $x$ by moving to $M(x)$. If $x$ were unmatched, the play $v,x_1,M(x_1),\dots,x$ would be an $M$-augmenting path from the unmatched $v$, contradicting maximality; $M(x)$ is unvisited because the visited vertices are $v$ and complete $M$-pairs. So the second player always has a move, and the first player loses. (b) If every maximum matching covers $v$, the first player moves to $M(v)$ and then always to $M(x)$. If the second player reached an $M$-unmatched $x$, the alternating path $v,M(v),\dots,x$ of even length $P$ would give the maximum matching $M\triangle P$ missing $v$, a contradiction; $M(x)$ is unvisited as before.
\end{proof}

\begin{inp}[{Fenner, Gurjar and Thierauf \cite[Thm.~3.1]{fgt16}}]\label{inp:fgt}
``For bipartite graphs, PM and Search-PM are in quasi-NC$^2$.''
\end{inp}

Here PM asks whether a given graph has a perfect matching, and quasi-NC$^k$ consists of the problems with uniform circuits of size $2^{\log^{O(1)}N'}$ and depth $O(\log^kN')$, uniformity meaning that local queries about the circuit are answered in time $\mathrm{polylog}(N')$, $N'$ the number of nodes \cite[\S2.1]{fgt16}; for PM the circuits have size $2^{O(\log^2N')}$ and depth $O(\log^2N')$ \cite{fgt16}.

\begin{proof}[Proof of Theorem~\ref{thm:ko}(a)]
Write $w=|S_0|$.

\emph{Graph.} Use $G$ of Lemma~\ref{lem:uvg} with every pendant present: one vertex $x_S$ for each $S$ of weight $w$ or $w+1$, joined to $S$ iff $E(S)$, isolated otherwise; an isolated vertex changes neither the game nor $\nu$. $G$ is bipartite with sides $L=\{S:|S|=w\}\cup\{x_T:|T|=w+1\}$ and $R=\{S:|S|=w+1\}\cup\{x_S:|S|=w\}$, so $|L|=|R|=\binom nw+\binom n{w+1}$, and $|V(G)|\le2^{n+1}$. Each vertex has an $O(n)$-bit name, and the adjacency of two names is decided in space $\poly(n)$, with at most one call of the machine for $E$.

\emph{Padded graph.} For $0\le k\le\min(|L|,|R|)$, let $G_k$ be $G$ with $|L|-k$ new right vertices joined to all of $L$ and $|R|-k$ new left vertices joined to all of $R$. Then $\nu(G)\ge k$ iff $G_k$ has a perfect matching: a $k$-matching of $G$ extends by matching the unmatched vertices of $L$ to the new right vertices and those of $R$ to the new left vertices; conversely, in a perfect matching of $G_k$ the new right vertices absorb exactly $|L|-k$ vertices of $L$, so the other $k$ vertices of $L$ are matched inside $G$. The same construction applies to $G-S_0$, with sides $L\setminus\{S_0\}$ and $R$ and $0\le k\le|L|-1$. $G_k$ is bipartite with $N'\le2^{n+2}$ vertices, and its bi-adjacency bits are computable on demand from vertex indices, since ranking and unranking vectors of fixed weight takes polynomial time.

\emph{Space.} By Input~\ref{inp:fgt}, PM on $G_k$ has a uniform circuit of size $2^{O(\log^2N')}=2^{O(n^2)}$ and depth $O(\log^2N')=O(n^2)$, with local queries answered in time $\poly(n)$. Evaluate its output gate depth-first, recomputing the inputs of each gate through local queries instead of storing values \cite{borodin77}. The stack holds, per level, a gate name and a child index of $O(n^2)$ bits each, so $O(n^4)$ bits in all, plus $\poly(n)$ for the queries; an input gate is a bit of the bi-adjacency matrix of $G_k$, computed on demand from two vertex names, reusing the space of the machine for $E$.

\emph{Winner.} The first player wins iff $S_0$ is in every maximum matching of $G$, iff $\nu(G-S_0)<\nu(G)$. Compute $\nu(G)$ as the largest $k$ for which $G_k$ has a perfect matching, and $\nu(G-S_0)$ likewise, with an $(n+2)$-bit counter over $k\le2^{n+1}$, reusing space between calls.
\end{proof}

\begin{remark}[Avoiding the uniformity of the whole circuit family]\label{rem:det}
Fenner, Gurjar and Thierauf assert the uniformity of their circuits with a proof sketch. The same space bound follows from their explicit construction \cite[Lemma~3.7]{fgt16}, which produces in quasi-NC$^1$ a list of $O(N'^{6\log N'})$ weight functions with $O(\log^2N')$-bit weights, one of which is isolating for any bipartite graph on $N'$ nodes. For each, test $\det A\ne0$, where $A_{ij}=2^{w(e)}$ on edges and $0$ otherwise; $\det A=0$ when there is no perfect matching, and $\det A\ne0$ when $w$ is isolating \cite[\S2.2]{fgt16}. $A$ has $N'/2$ rows and entries of $N'^{O(\log N')}$ bits, each computable on demand, and an integer determinant is computable in space $O(\log^2(\text{input size}))=O(n^4)$ by Berkowitz's division-free algorithm \cite{berkowitz84}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:ko}(b)]
Composing the reduction with the algorithm of (a) decides, in polynomial space, every problem that reduces to these instances. If every problem in $\EXPTIME$ reduced to them, $\EXPTIME$ would be contained in $\PSPACE$. By Lemma~\ref{lem:layers} the conclusion is the same for positional and for situational superko, and nothing in the argument depends on the role of the kos.
\end{proof}

Hearn \cite[p.~122]{hearn06} and Demaine and Hearn \cite[\S4.5]{dh09} state the $\EXPTIME$ bound for positions whose dynamic state is all in kos, in a sentence each, via the polynomial-time solution of Undirected Vertex Geography on the exponential position graph; the two-layer structure, the pendant treatment of exits and the $\PSPACE$ bound are the additions. Theorem~\ref{thm:ko} does not cover positions where a pass is playable without losing (a pass changes the mover but not the positional history, so play leaves the two layers), reversible shapes that are not simple kos, or exits that are not decidable in polynomial space. Theorem~\ref{thm:pass} (Section~\ref{sec:pass}) treats the first case under positional superko.

\section{Clocks, and what remains for a bare position}\label{sec:clocks}

A natural attempt at $\EXPTIME$-hardness from a bare position attaches to Robson's ko game a forced, capture-based clock, so that superko is vacuous on the main line. This section shows which forms of that attempt fail and which survive. Write A for the attacker, who needs an exit, and D for the defender, who wins if play never ends; $E_A$ and $E_D$ are $E$ at A's and at D's turns (by Lemma~\ref{lem:layers} the layer fixes the mover). A \emph{tempo-neutral refresh} owned by a player P is an exchange of a P-move and a forced reply, in a part of the board that never returns to an earlier state; after it P is to move again and no earlier whole-board position can recur.

\subsection{Clocks that fail}

\begin{lemma}[Defender-owned refresh]\label{lem:o2}
Assume (I) which ko moves and exits are available, and what each exit is worth, depend only on the ko vector and the player to move, not on the state of the refresh part; and (X) the refresh lasts as long as the game: either the supply is unlimited and infinite play is a win for D, or the game ends as a win for D when the supply is exhausted. Let D own a tempo-neutral refresh available at each of his turns. Then D holds the ko vector at $S_0$ at every turn of A, and with A to move first, A wins iff $E_A(S_0)$. The same holds if A also owns a refresh.
\end{lemma}

\begin{proof}
After A flips coordinate $i$, D refreshes and flips $i$ back, which is legal because the position is new. A's next move cannot be $i$ again, since it would repeat the position after the refresh, so he flips some $i'\ne i$ (if he has none he is stuck), and D repeats. (If D moves first, D wins: under (X) he may refresh until expiry, or freeze the vector after a flip $j$ with $E_A(S_0-e_j)$ false when one exists.) D's strategy ignores A's refreshes, which leave the ko vector at A's turns at $S_0$. Without (X), after the last refresh the ko game from $S_0$ simply resumes and nothing is decided.
\end{proof}

So with ko variables the defender must not own a tempo-neutral clock whose expiry is scored for him. Without (X), Lemma~\ref{lem:o2} says nothing.

\begin{remark}[An attacker-owned refresh is not trivial]\label{rem:attacker}
The mirror statement is false: D wins by preventing a target, which freezing $S_0$ at A's turns achieves, while A must reach one, and freezing the vector at D's turns reaches nothing. Counterexamples, by exhaustive solution: the refresh is the owner's move plus a forced reply, resets the superko history and leaves the owner to move; it is unlimited; play that never ends is a win for D; A $=$ White moves first; vectors are the sets of coordinates equal to $1$. For $n=4$ and $S_0=\{a,b\}$: with $E_A=\{\{a,d\}\}$ and $E_D=\{\{a,c,d\}\}$ A loses, and with $E_A=\{\{a,c\},\{b,d\},\{c,d\}\}$ and $E_D=\emptyset$ A wins; both have $E_A(S_0)$ false and no exit at either neighbour $\{a,b,c\},\{a,b,d\}$ of $S_0$. A pair agreeing on $E$ at every vector within Hamming distance $2$ of $S_0$: $n=5$, $S_0=\{a,b\}$; with no exits at all A wins, and with $E_A=\{\{c,e\}\}$, $E_D=\{\{a,c,d\},\{a,c,e\}\}$ A loses. So the value of a game with an attacker-owned tempo-neutral clock is not determined by $E$ at the vectors within Hamming distance $2$ of $S_0$. Version~1 left its complexity open for clocks not made of simple kos (route (K$'$) below). By Theorem~\ref{thm:reset}(a), with A to move first, A wins iff he wins the ko game without refreshes; the four instances above agree with this (Appendix~\ref{app:checks}).
\end{remark}

\begin{lemma}[A tick deletes a ban]\label{lem:o3a}
If the clock part of the board takes a fresh value between two consecutive formula moves $m_k$ and $m_{k+1}$, positional superko cannot forbid $m_{k+1}$ from undoing $m_k$. So a clock that ticks once per round keeps the immediate-retake ban for at most one player, and a clock that ticks after every formula move keeps none. A ko formula game with a two-sided ban (Robson's game as reported by Zhang: ``A player can not immediately revert the opponent's last move'' \cite[p.~9]{zhang19}) is therefore not simulated exactly by position plus clock for any tick schedule: each tick frees the next mover from the ban, and a stretch of six or more formula moves without a tick adds bans that the basic ko rule does not have (a triple-ko cycle closes after six captures; cycles of length four cannot occur once immediate retakes are banned).
\end{lemma}

\begin{proof}
After the tick the position that $m_{k+1}$ would recreate carries a clock value that never occurred, so it is new. For the last claim: with a two-sided ban, a cycle of four formula moves would need the second A-flip and both D-flips to undo each other, each such undo an immediate retake; the cycle A1, D2, A3, D1, A2, D3 of length six closes.
\end{proof}

\begin{lemma}[An independent clock cannot force a periodic tick]\label{lem:o3b}
Assume the product hypothesis: the whole-board position is a pair $(S,t)$ of a ko vector and a clock value; which formula moves and exits are available at $(S,t)$, what they lead to and what each exit is worth, does not depend on $t$; and which clock moves are available at $(S,t)$, and what they threaten, does not depend on $S$. Consider the round shape ``A flips a ko, D flips a ko, then A must tick''. Then the tick-due phase is not a function of the position, and A may decline the tick; if he withholds it, play at fixed $t$ is the ko game of Section~\ref{sec:ko}.
\end{lemma}

\begin{proof}
After D's flip the position is $(S'',t)$ with A to move, $t$ being the clock value at the start $(S,t)$ of the round. $S''$ is itself a round-start vector, reached by one round from $S$, so under the product hypothesis A's formula moves at $(S'',t)$ are exactly as available as at a round start. The only history-dependent rule is superko, which forbids A only the vectors already seen at clock value $t$.
\end{proof}

A clock that reads $S$ is part of the computation and is not covered. In this round shape the tick is an A-move with a forced D-reply after which A starts the next round, that is, an attacker-owned tempo-neutral refresh; Lemma~\ref{lem:o3b} shows only that A cannot be forced to tick, and A may still tick whenever it helps him. That game is covered neither by Lemma~\ref{lem:o2} (Remark~\ref{rem:attacker}) nor by Lemma~\ref{lem:o3c}; when the clock is not made of simple kos, Theorem~\ref{thm:ko} does not cover it either (route (K$'$)). Theorem~\ref{thm:reset} covers it, for every clock (Corollary~\ref{cor:Kprime}). Lemma~\ref{lem:o3b} is proved for this round shape only. A tick after every formula move is not covered by the argument; if such a tick were forced, Lemma~\ref{lem:o3a} leaves no ban at all and D undoes each A-flip at once, so the game is decided by $E_A(S_0)$ as in Lemma~\ref{lem:o2} (under its hypotheses).

\begin{lemma}[Tempo-costing ticks of one player]\label{lem:o3c}
Assume the product hypothesis and exits decidable in polynomial space, and suppose only D may tick, at the cost of his move (a fresh, never recurring clock value; A then moves again). Then at most $n+1$ epochs occur and the game is in $\PSPACE$. The same holds if only A may tick at the cost of his move.
\end{lemma}

\begin{proof}
Each D-tick lets A move twice in a row on the formula part, which shifts the weight window of Lemma~\ref{lem:layers} by one in A's favour, so at most $n$ ticks occur. After a tick the history is fresh, so the value is obtained by a recursion of depth at most $n$ in which each level is a ko game whose exits include ``tick'', valued by the next level; by Theorem~\ref{thm:ko}(a) each level is decided in polynomial space. In the mirror case each A-tick lets D move twice and lowers the window by one, and the same recursion applies, with depth at most $|S_0|+1$.
\end{proof}

In particular, a defender who alone may tick and needs exponentially many fresh positions cannot pay a tempo for each. Not covered: tempo-costing ticks available to both players (the window can then move both ways).

\paragraph{Summary.} With simple kos as the only reversible variables: a tight family whose clock is also made of kos, with exits decidable in polynomial space, is in $\PSPACE$ (Theorem~\ref{thm:ko}). An independent clock (two-way product hypothesis) cannot be forced to tick in the round shape of Lemma~\ref{lem:o3b}; it trivializes the game if it is tempo-neutral and owned by the defender, with expiry scored for him (Lemma~\ref{lem:o2}); and it gives at most $n+1$ epochs, hence $\PSPACE$, if one player pays a tempo per tick and exits are decidable in polynomial space (Lemma~\ref{lem:o3c}). A black-box transfer of Robson's theorem as an exact simulation, basic-ko position plus independent clock, fails because the two-sided ban is lost for every tick schedule (Lemma~\ref{lem:o3a}). Not excluded by these lemmas, for clocks not made of simple kos: an independent clock that the attacker advances tempo-neutrally at will, which Theorem~\ref{thm:reset} now covers (Corollary~\ref{cor:Kprime}), and tempo-costing ticks for both players, which remains open. A clock made of simple kos falls under Theorem~\ref{thm:ko} when the family is tight and exits are decidable in polynomial space: a tick is then an attacker ko capture plus a forced defender ko capture. We do not show that every black-box transfer of a basic-ko hardness proof by adding an independent clock fails.

\subsection{Routes not excluded in version 1}\label{sec:routes}

Version~1 listed the following three routes. Route (K$'$) is closed in Section~\ref{sec:reset} (Corollary~\ref{cor:Kprime}); routes (K) and (N) remain open.

\paragraph{(K) Ko variables with a coupled, non-ko, forced clock.} The clock is not made of kos (so Theorem~\ref{thm:ko} does not apply) and shares groups with the formula part (so the product hypothesis of Lemma~\ref{lem:o3b} fails, and its tick can be forced by liberties). With one tick per round (A flips, D flips, tick), superko gives exactly: D may not undo A's last flip; A may undo D's (Lemma~\ref{lem:o3a}). Open sub-steps:
\begin{itemize}
\item[(K1)] $\EXPTIME$-hardness of the \emph{one-sided} ko formula game: A changes a variable $0\to1$, D changes a different variable $1\to0$ than the one A just set, A wins if a monotone condition holds at his turn, and infinite play is a win for D. Robson's reported game has the ban on both sides and is known to us secondhand only; we know of no source that treats the one-sided game.
\item[(K2)] The coupled clock gadget. A necessary condition, from the proof of Lemma~\ref{lem:o3b}: the phase ``tick due'' must be readable from the position, although the ko vector before and after a round has the same weight. If the phase is carried by the liberties of one group with ko set $K_\theta$, a round (A adds $i$, D removes $j$) changes that liberty count by $[i\in K_\theta]-[j\in K_\theta]$, which is $0$ when both lie in $K_\theta$; so the kos must be split into classes that the rounds are forced to use alternately. We know of no such gadget in the literature.
\end{itemize}

\paragraph{(K$'$) Ko variables with an independent clock, not made of simple kos, that the attacker advances tempo-neutrally at will.} The clock satisfies the two-way product hypothesis of Lemma~\ref{lem:o3b}; a tick is an A-move with a forced D-reply after which A moves again, so it resets the superko history, and A ticks whenever it helps him. This is exactly the option Lemma~\ref{lem:o3b} leaves to A. The clock must not be made of simple kos: with a ko clock, a tick is an A ko capture plus a forced D ko capture, the whole position is a tight all-ko family, and Theorem~\ref{thm:ko} gives $\PSPACE$ whenever exits are decidable in polynomial space. For a clock that is not made of kos, none of Lemma~\ref{lem:o2} (defender-owned only; Remark~\ref{rem:attacker}), Lemma~\ref{lem:o3c} (tempo-costing ticks) or Theorem~\ref{thm:ko} (the clock is not made of kos) covers the game; Theorem~\ref{thm:reset} does (Corollary~\ref{cor:Kprime}). Version~1 listed these sub-steps as open:
\begin{itemize}
\item[(K1$'$)] $\EXPTIME$-hardness of the ``attacker may reset history'' ko game. This is the ko game of Definition~\ref{def:kogame} in which A may, at any of his turns and at most $T$ times ($T$ given in binary), reset the superko history to the current vector and move again; exhaustion of the resets is scored for D. It contains A's line ``reset every round'', which is the one-sided game (K1), and adds A's option to keep bans on D. The game is in $\EXPTIME$: let $V_r$ be the set of vectors from which A wins with fresh history and $r$ resets left; $V_r$ is the first-player win set of the two-layer Undirected Vertex Geography of Lemma~\ref{lem:uvg} with A-pendants at $E_A\cup V_{r-1}$, $V_r$ grows with $r$, and it is constant once $r$ exceeds $2^n$. For $T$ polynomial in $n$ the game is in $\PSPACE$ by the recursion of Lemma~\ref{lem:o3c}, so hardness needs exponential $T$. Version~1 left its complexity open; by Theorem~\ref{thm:reset}(c) it is in $\PSPACE$ for every $T$ when exits are decidable in polynomial space. The complexity of (K1) is open (Remark~\ref{rem:forced}).
\item[(K2$'$)] The clock gadget: an independent part of the board, not made of simple kos, that A can advance by a tempo-neutral exchange (A-move, forced D-reply) at least $T$ times without any whole-board position recurring, and whose exhaustion is a win for D. Irreversible moves give only polynomially many ticks, so for exponential $T$ the gadget needs a reversible element that is not a simple ko (compare (N1) and Section~\ref{sec:cycle}). We know of no such gadget in the literature. Corollary~\ref{cor:Kprime} makes (K2$'$) moot.
\end{itemize}
(K$'$) needs (K1$'$) and (K2$'$), but not the coupling and forcing of (K2): its clock neither reads the formula part nor has to force its ticks.

\paragraph{(N) Variables that are reversible but not simple kos,} in which undoing the opponent's last move at once is structurally impossible, together with a forced clock. On this route the superko rule can be made exactly vacuous. The abstract part is standard: for a reachability game with $M$ positions, the attacker wins iff he wins within $M$ rounds (positional attractor strategy), so a forced clock with at least $M$ ticks, one per round, turns ``infinite play is a win for the defender'' into ``expiry is a win for the defender'', and no whole-board position recurs because the clock value never recurs. Requirements for the Go part:
\begin{itemize}
\item[(N1)] A variable gadget in which a change by one player cannot be undone by the other in one move, and whose two directions each cost the owner exactly one tempo. Every cycle in the position graph uses moves of both colours (a stone leaves the board only by the opponent's capture when suicide is forbidden), so a ``private'' reversible variable is necessarily a macro of the owner's stone plus forced replies. (Section~\ref{sec:cycles} treats the shortest such cycles.) Source games with private variables and no ko-type rule are G6 as printed in \cite[p.~58]{hearn06}, or Hearn's two-player constraint logic \cite[Thms.~22--23]{hearn06}.
\item[(N2)] A forced clock coupled through shared groups, as in (K2); a clock the defender may advance freely and without cost is useless when expiry is scored for him (he advances it to the end at once), and a clock he pays a tempo for cannot run for exponentially many ticks.
\item[(N3)] Tightness without a history: every pass and every off-line move must lose by a capture. Bl\"aser and Czerner obtain this from exponentially many premarked positions \cite[Cor.~5.10]{bc26}; from a bare position it has to come from an atari race, in which each main-line move both answers a threat and makes one.
\item[(N4)] Planarity: a group is a connected set of stones, so the incidence structure ``which variable gadget borders which group'' must be drawn without crossings of groups of opposite colours.
\end{itemize}

Two small observations for these routes:

\begin{lemma}[Superko forces an undirected path]\label{lem:path}
If a region of the position graph is an undirected path $p_0-p_1-\dots-p_M$ whose edges are traversed forwards alternately by the two players (and backwards by the other player, as with ko captures), and leaving the path loses, then from $p_0$ the play $p_0,p_1,\dots,p_M$ is forced under positional superko.
\end{lemma}

\begin{proof}
At $p_k$ the only moves are to $p_{k-1}$, which has occurred, and to $p_{k+1}$.
\end{proof}

So superko itself supplies the ``forced, deviation-punishing'' property of a clock once the path exists; what has to be built is the path, exponentially long and with liberties ruling out every other capture, and its coupling to the rounds. By Theorem~\ref{thm:ko}, for a tight family with exits decidable in polynomial space, the rest of the construction must then contain a non-ko element. By Lemma~\ref{lem:R}(a) the edges of such a path are single-stone capture pairs at adjacent points.

\paragraph{Pebble form of (K1).} In the one-sided game the ko vector at A's turns is a set $S$ of fixed size. A round is: A adds a new element $i$, then D deletes an element of $S$ other than $i$. All difficulty is in the constraints on D's deletion (in a race, D must delete a ko that gives a liberty to each of his groups in atari): without constraints A never holds more than two elements of a fixed target set at his turn, so the constraints carry the whole instance.

\subsection{The 4-move cycle from a bare position}\label{sec:cycle}

The only reversible gadget other than a ko that we found in the literature is Bl\"aser and Czerner's 4-move cycle (Figure~\ref{fig:cycle}). With its walls taken as uncapturable, its states give the (Black wall, White wall) the liberties A $(0,2)$, B $(2,1)$, C $(1,1)$, D $(1,0)$ inside the window; the complete local state graph reachable from A, with all local plays of both colours, has $31$ states.

\begin{lemma}[A ko with one memory bit]\label{lem:membit}
Put $v(\mathrm A)=v(\mathrm C)=0$, $v(\mathrm B)=v(\mathrm D)=1$ \cite[Lemma~5.9]{bc26} and $h(\mathrm A)=h(\mathrm B)=0$, $h(\mathrm C)=h(\mathrm D)=1$. A Black cycle move raises $v$ from $0$ to $1$ and leaves $h$; a White cycle move lowers $v$ from $1$ to $0$ and toggles $h$.
\end{lemma}

So on $n$ cycles with strictly alternating cycle moves the number of cycles with $v=1$ (``pending'') takes two consecutive values, as for kos (Lemma~\ref{lem:layers}), and the position graph differs from the ko graph only in that White's take-back lands on a new vertex ($h$ toggled). Black's move proposes a cycle; White's move disposes of one pending cycle.

\begin{corollary}\label{cor:bare}
Count the start position as visited, as in Go and as in the Generalized Geography of \cite[p.~2]{bc26}. If Black is to move and no cycle is pending, every White reply is forced (the unique pending cycle), and Black wins the cycle game in three plies: $\mathrm A\to\mathrm B$, $\mathrm B\to\mathrm C$, $\mathrm C\to\mathrm D$ on one cycle, after which White's only cycle move $\mathrm D\to\mathrm A$ recreates the starting position and is illegal under positional and under situational superko. The same holds from any start in which no cycle is pending: a cycle in C goes $\mathrm C\to\mathrm D\to\mathrm A\to\mathrm B$, and then White's $\mathrm B\to\mathrm C$ repeats the start. Hence Static Geography with no premarked vertex, started at a vertex with no pending cycle, is a trivial Black win under this convention; if White moves first there, he has no move. From a bare position a 4-move cycle is a 3-move path. From a start with a pending cycle the game is not a trivial Black win: for $n=1$ and $v_0=\mathrm B$, Black loses whoever moves first (Black first has no edge, and with White first the play $\mathrm B\Rightarrow\mathrm C$, $\mathrm C\to\mathrm D$, $\mathrm D\Rightarrow\mathrm A$ leaves Black only $\mathrm A\to\mathrm B$, back to $v_0$); an exhaustive search for $n\le3$ finds Black losing from exactly half of the pairs (start, first mover), all with a pending cycle at the start. Read literally, \cite[Def.~6.1]{bc26} makes the initial vertex visited only when the token moves onto it, so $v_0$ is visited at the start only if it is premarked; then with no premarks White's $\mathrm D\to\mathrm A$ back to $v_0$ is legal, and for $n=1$ White wins (Black at A has only $\mathrm A\to\mathrm B$, already visited).
\end{corollary}

Any position-only use of these gadgets therefore needs other board changes between two visits of a cycle state, and a replacement for the premarking that carries the whole instance in Bl\"aser and Czerner's reduction.

\paragraph{Premarking by liberties.} If the walls of several cycles are joined into one group with no other liberty, the group is captured exactly at the configurations in which every one of those cycles is in a state giving it no liberty: a subcube of $\{\mathrm A,\mathrm B,\mathrm C,\mathrm D\}^n$. So a bare position can forbid a union of polynomially many subcubes (a DNF), where Bl\"aser and Czerner's history forbids an arbitrary circuit-defined set. On the four cycle states the subcubes are of two kinds only: a Black group dies when all its cycles are in A (the only cycle state with Black-wall liberty $0$), a White group when all its cycles are in D. Whether geography on a product of 4-move cycles with a DNF-forbidden set is hard, and whether the off-cycle local plays can all be punished, is open.

\section{Attacker resets are worthless}\label{sec:reset}

This section proves Theorem~\ref{thm:reset} and applies it to route (K$'$). Fix a ko game $(n,S_0,\text{first mover},E)$ as in Definition~\ref{def:kogame}, with players $P$ and $Q$ ($P$ is either White or Black). By Lemma~\ref{lem:layers} every vector reached has a fixed mover, so the vectors split into the $P$-layer $\Lambda_P$ and the $Q$-layer $\Lambda_Q$, and $E$ splits into $E_P\subseteq\Lambda_P$ and $E_Q\subseteq\Lambda_Q$. Let $G$ be the two-layer graph of Lemma~\ref{lem:uvg}: hypercube edges between the layers, and a pendant $x_S$ at each $S\in E_P\cup E_Q$. The reset game and the set $V_0$ are defined before Theorem~\ref{thm:reset}. By the matching criterion (Input~\ref{inp:fsu} and the proof after it), $V_0=\Lambda_P\cap(\text{vertices covered by every maximum matching of }G)$.

\subsection{Gallai--Edmonds facts}\label{sec:ge}

For a finite graph $H$ let $\GD(H)$ be the set of vertices missed by at least one maximum matching, $\GA(H)$ the set of vertices outside $\GD(H)$ with a neighbour in $\GD(H)$, and $\GC(H)$ the rest. We use the following parts of the Gallai--Edmonds structure theorem \cite[Thm.~3.2.1]{lp86}: every component of $H[\GD(H)]$ is factor-critical, and every maximum matching of $H$ consists of a near-perfect matching of each component of $H[\GD(H)]$, a perfect matching of $H[\GC(H)]$, and edges matching all of $\GA(H)$ to vertices in distinct components of $H[\GD(H)]$.

For bipartite $H$ a factor-critical component is a single vertex: a factor-critical graph has an odd number of vertices, and deleting a vertex of the smaller side of a bipartite graph with an odd number of vertices leaves sides of different sizes and no perfect matching, unless the graph is one vertex. Hence, for bipartite $H$:
\begin{itemize}
\item[(GE1)] $\GD(H)$ is independent, so every neighbour of a vertex of $\GD(H)$ lies in $\GA(H)$;
\item[(GE2)] every maximum matching $M$ covers every vertex of $\GA(H)$, and $M(u)\in\GD(H)$ for $u\in\GA(H)$;
\item[(GE3)] a vertex with a pendant neighbour (a neighbour of degree $1$) is covered by every maximum matching, hence is not in $\GD(H)$: if $M$ missed it, $M$ plus the pendant edge would be a larger matching.
\end{itemize}
For bipartite graphs, (GE1)--(GE3) and the vertex cover $K^*$ in the proof of Lemma~\ref{lem:ge-delete} also follow directly from K\H{o}nig's theorem. The graph $G$ is bipartite, with sides the $P$-layer together with the pendants of $Q$-layer vectors and the $Q$-layer together with the pendants of $P$-layer vectors, so (GE1)--(GE3) apply to $G$.

\subsection{Proof of Theorem~\ref{thm:reset}}

\emph{$Q$'s strategy $\sigma$.} $Q$ plays in epochs; an epoch starts when $P$ is to move at a vector $s\in\GD(G)\cap\Lambda_P$ with visited set $\{s\}$ (at the start, or right after a reset at $s$). At the epoch start $Q$ fixes a maximum matching $M$ of $G$ missing $s$, and for the rest of the epoch answers every $P$-move to a $Q$-layer vector $x$ by moving to $M(x)$; when $M(x)$ is the pendant $x_x$, this is $Q$'s exit, which wins.

\emph{Claim: under $\sigma$, $P$ never wins.} Within an epoch started at $s$:
\begin{enumerate}
\item Every $P$-turn vector lies in $\GD(G)\cap\Lambda_P$. This holds at $s$. If $P$ is at $y\in\GD(G)$ and moves to $x$, then $x\in\GA(G)$ by (GE1): $x$ is a neighbour of $y$ in $G$, since $P$'s moves are along hypercube edges, and $y$ has no pendant by (GE3), since $y\in\GD(G)$. By (GE2) $x$ is $M$-covered and $M(x)\in\GD(G)$. If $M(x)$ is a pendant, $Q$ exits and wins; otherwise $M(x)$ is a $P$-layer vector in $\GD(G)$.
\item $Q$'s answer is legal: $M(x)$ is unvisited. The visited set of the epoch is $s$, which is $M$-unmatched, together with complete $M$-pairs $\{x',M(x')\}$ from earlier rounds. $x$ was unvisited before $P$'s move, the pairs are disjoint, and $M(x)\neq s$; so $M(x)$ is unvisited. This is part~(a) of the proof after Input~\ref{inp:fsu}, with (GE2) in place of the augmenting-path step.
\item $P$ never exits: an exit of $P$ at $y$ means $y\in E_P$, so $y$ has a pendant and $y\notin\GD(G)$ by (GE3), contradicting item~1.
\end{enumerate}
A reset by $P$ happens at a $P$-turn vector, which lies in $\GD(G)\cap\Lambda_P$ by item~1, so it starts a new epoch of the same kind. Hence under $\sigma$ every play either ends with $P$ stuck or $Q$ exiting, or runs through infinitely many epochs or until the supply is exhausted; in each case $Q$ wins.

\emph{(a).} If $S_0\in V_0$, $P$ wins without ever resetting. If $S_0\notin V_0$, then $S_0\in\GD(G)$ by the matching criterion ($S_0$ is a $P$-layer vector not covered by every maximum matching), the play starts with an epoch at $S_0$, and $Q$ wins with $\sigma$.

\emph{(b).} Write $\Gamma'$ for the reset-free ko game with exit predicates $E'_P=E_P\cup V_0$ and $E'_Q=E_Q$. By (a), a reset at $y$ with any remaining supply is worth exactly $[y\in V_0]$, so the reset game is $\Gamma'$. In detail: if $P$ wins $\Gamma'$, $P$ plays his winning strategy without resetting until it would take an exit at a vector $y$; if $y\in E_P$ he exits; if $y\in V_0$ he resets at $y$ (supply $N\ge1$) and then wins from $y$ by (a) without further resets. If $Q$ wins $\Gamma'$ with a strategy $\tau$, $Q$ plays $\tau$ until $P$'s first reset. $\tau$ never lets $P$ stand at a vector of $V_0$ at his turn, since that would be a winning exit in $\Gamma'$. So $P$'s first reset, if any, happens at $y\in\Lambda_P\setminus V_0=\GD(G)\cap\Lambda_P$, which starts an epoch; from then on $Q$ plays $\sigma$ and wins by the claim. If $P$ never resets, $\tau$ wins.

\emph{(c).} Membership in $V_0$ is decided in space $\poly(n)$: $S\in V_0$ iff $\nu(G-S)<\nu(G)$, the equivalent form of the matching criterion, and both matching numbers are computed in space $\poly(n)$ as in the proof of Theorem~\ref{thm:ko}(a), with $S$ in place of $S_0$. So $E'$ is decidable in space $\poly(n)$, and $\Gamma'$ is a ko game with polynomial-space exits, which Theorem~\ref{thm:ko}(a) decides in space $\poly(n)$. With $P$ first, (a) says that $\Gamma'$ is not even needed. For $N=0$ the game is the reset-free game. \qed

\begin{remark}\label{rem:qfirst}
Part~(b) is needed: when $Q$ moves first, a reset can help $P$, because it removes $Q$'s start vector from the visited set. In $53$ of $300$ random instances the value with resets and $Q$ first differs from the reset-free value (Appendix~\ref{app:checks}).
\end{remark}

\begin{remark}[Forced resets]\label{rem:forced}
Forced resets are different. If a reset is forced after every round ($P$ moves, $Q$ moves, reset: route (K) with one tick per round), $\sigma$ still works, since each forced reset happens at a $P$-turn vector of $\GD(G)$, so $P$'s win set is contained in $V_0$. But $P$ can lose vectors of $V_0$, because after $P$ backtracks $Q$ may return to the round's start vector, which Undirected Vertex Geography forbids. In random instances the win set with forced resets is a proper subset of $V_0$ in $32$ of $200$ and in $81$ of $600$ cases, and never a non-subset (Appendix~\ref{app:checks}). So Theorem~\ref{thm:reset} does not decide (K1).
\end{remark}

\subsection{\texorpdfstring{Route (K$'$) is closed}{Route (K') is closed}}

Who owns the clock matters only through $\sigma$: the claim uses nothing about the clock beyond ``a reset happens at $P$'s turn''. So Theorem~\ref{thm:reset} covers every attacker-owned tempo-neutral clock under the product hypothesis of Lemma~\ref{lem:o3b}, whatever it is made of.

\begin{corollary}\label{cor:Kprime}
Let a polynomial-time reduction output Go positions whose reversible state, apart from a clock, consists of simple-ko variables, tight in the sense of Definition~\ref{def:tight} (passes and non-ko formula moves lose or have a value depending only on the ko vector), together with the ko data, as in Theorem~\ref{thm:ko}(b): the kos, $S_0$ and a description of $E$ decidable in polynomial space. Let the clock be independent (the two-way product hypothesis of Lemma~\ref{lem:o3b}), let only the attacker be able to start a tick, each tick being an attacker clock move with a forced clock reply that leaves the attacker to move, and let no clock value ever recur; if the defender moves first, let the reduction also output whether at least one tick is available. Then the winner is decidable in polynomial space. So no such reduction shows $\EXPTIME$-hardness of \Prob{PSK-Win}(position) unless $\EXPTIME=\PSPACE$. This closes route (K$'$) of Section~\ref{sec:routes} for every clock, ko or not; (K2$'$) is moot. (The sub-step (K1$'$) and hypothesis (X) of Lemma~\ref{lem:o2} score the clock's exhaustion for the defender; for a clock with $T$ ticks that is supply $T-1$ in the reset game, which ``every supply'' covers.)
\end{corollary}

\begin{proof}
A clock tick resets the superko history, since the clock value is fresh and never recurs, so no earlier whole-board position can recur; and it returns the move to the attacker. By the product hypothesis the formula part sees only the reset. Apply Theorem~\ref{thm:reset}(c) with $P$ the attacker.
\end{proof}

\section{Non-losing passes}\label{sec:pass}

Theorem~\ref{thm:ko} needs tightness, which for a pass means that it loses or is valued by the ko vector alone (Definition~\ref{def:tight} and the discussion after it). In Go a pass is always legal; under positional superko a pass adds nothing to the history, and two consecutive passes end the game (Section~\ref{sec:rules}). This section proves Theorem~\ref{thm:pass}. The rule is positional superko, PSK-NS or PSK-TT. We write A for the player who raises coordinates and D for the player who lowers them.

\subsection{The game with passes}

\begin{definition}[Ko game with passes]\label{def:passgame}
As Definition~\ref{def:kogame}: vectors $S\in\{0,1\}^n$, A raises a coordinate, D lowers one, a ko move may not produce a vector seen before, and the start vector counts as seen. There are exits $E_A(S)$ (A to move at $S$ has a winning non-ko move) and $E_D(S)$. In addition either player may pass at any turn; a pass adds nothing to the history; after a pass the opponent may pass too, which ends the game with outcome $F(S)$ ($F(S)$ true means that A wins). Non-ko moves are tight: their value depends on $S$ and the mover only.
\end{definition}

In an all-ko Go family under PSK-NS with area scoring, $F(S)$ is the area count of the board with ko vector $S$ compared with the komi.

\emph{Equal-valued kos.} We say that $F$ \emph{depends only on the count} if $F(S)=g(|S|)$ for some $g$. This holds when every ko adds the same amount to its holder's area, since the rest of an all-ko family is static: non-ko moves are tight exits, and a pass changes nothing. A simple ko is a pair of adjacent points $x,y$ such that the holder's stone is a one-stone chain whose only liberty is the other point; Lemma~\ref{lem:R}(a) below is the converse, that every two-way edge has this form.

\begin{lemma}[Simple kos are equal-valued]\label{lem:equal}
For families whose reversible state is $n$ disjoint simple kos with fixed surrounds, under area scoring of the board as it stands, $F$ depends on $|S|$ only.
\end{lemma}

\begin{proof}
When A holds a ko, with an A stone at $x$ and $y$ empty, every neighbour of $y$ other than $x$ is an A stone: these stones surrounded D's stone at $y$ when D held the ko, and that stone had no liberty other than $x$. So the empty point $y$ reaches only A; symmetrically when D holds. Under area scoring of the board as it stands (Section~\ref{sec:rules}) the holder of each ko owns exactly its two points, so $F(S)=[c+4|S|\ge c']$ for constants $c,c'$ fixed by the static part, the komi and $n$: A's area minus D's area changes by $4$ per ko.
\end{proof}

\subsection{The window chain}

For $k=-1,0,\dots,n$ let $W_k$ be the two-layer graph of Lemma~\ref{lem:uvg} between the layers $\Lambda_k=\{S:|S|=k\}$ and $\Lambda_{k+1}$ ($\Lambda_{-1}=\Lambda_{n+1}=\emptyset$), with A to move on $\Lambda_k$ and D to move on $\Lambda_{k+1}$: $n+2$ windows. Write $(S,\mathrm A)$ for the vector $S$ with A to move, and $(S,\mathrm D)$ likewise. Every ko move keeps the token inside one window: A's move from $(S,\mathrm A)$, $|S|=k$, goes to $(S+e_i,\mathrm D)\in W_k$, and D's move from $(T,\mathrm D)$, $|T|=k+1$, goes to $(T-e_j,\mathrm A)\in W_k$. A pass at $S$ moves the token from one window to the next across the layer of $S$: A's pass at $(S,\mathrm A)$ goes from $W_{|S|}$ to $(S,\mathrm D)\in W_{|S|-1}$; D's pass at $(T,\mathrm D)$ goes from $W_{|T|-1}$ to $(T,\mathrm A)\in W_{|T|}$. (A at weight $n$ or D at weight $0$ has no ko move; the windows $W_n$ and $W_{-1}$, with one empty layer, cover these cases.)

\begin{lemma}[Passes are one-way]\label{lem:oneway}
After a player passes at $S$ the opponent may end the game with outcome $F(S)$, so a pass at $S$ by the player $F(S)$ does not favour loses, and is the same as having no move (both lose). A pass by the favoured player hands the move to the opponent, who must make a ko move, take an exit, or lose. With $F(S)=g(|S|)$, the layer $\Lambda_k$ is crossed only downwards (A's passes, if $g(k)$ is an A-win) or only upwards (D's passes, if $g(k)$ is a D-win).
\end{lemma}

So with equal-valued kos the $n+2$ windows form a path whose links are one-way: the token never returns to a window it has left, and at most $n+1$ non-losing passes occur, since each of the layers $\Lambda_0,\dots,\Lambda_n$ is crossed at most once. With unequal ko values a layer can be crossed both ways at different vectors.

\emph{Twin constraint.} Positional superko forbids a ko move into any vector seen before, so when the token enters $W_j$ across a layer, the vectors of that layer visited in the window it came from are dead in $W_j$. This is the only way the history of one window acts in another: the other layer of $W_j$ was never visited before, since the windows are visited monotonically. In $W_j$ these dead vectors are exactly the vertices the \emph{passer} moves into in $W_j$: after A's pass from $W_{j+1}$, the dead vectors are on the top layer $\Lambda_{j+1}$ of $W_j$, which A enters and D only leaves; after D's pass from $W_{j-1}$, they are on the bottom layer $\Lambda_j$, which D enters and A only leaves.

\subsection{A deletion lemma}

\begin{lemma}[Gallai--Edmonds deletion]\label{lem:ge-delete}
Let $H$ be a finite bipartite graph with sides $U$, $V$, and $Y\subseteq U\cap(\GA(H)\cup\GC(H))$. Then $\nu(H-Y)=\nu(H)-|Y|$, and every vertex of $\GD(H)$ lies in $\GD(H-Y)$.
\end{lemma}

\begin{proof}
$K^*=\GA(H)\cup(\GC(H)\cap U)$ is a vertex cover: there is no edge inside $\GD(H)$ by (GE1), no edge between $\GD(H)$ and $\GC(H)$ by the definition of $\GA(H)$, and edges inside $\GC(H)$ join $U$ to $V$. Its size is $|\GA(H)|+|\GC(H)|/2=\nu(H)$, since by the structure theorem every maximum matching is perfect on $\GC(H)$ and matches $\GA(H)$ into the singleton components of $\GD(H)$. Since $Y\subseteq K^*$, $K^*\setminus Y$ covers $H-Y$, so $\nu(H-Y)\le\nu(H)-|Y|$; the reverse inequality is trivial. If $M$ is a maximum matching of $H$ missing $d\in\GD(H)$, then $Y$ is $M$-covered, since $Y\cap\GD(H)=\emptyset$, and $M$ minus the $|Y|$ edges at $Y$ is a matching of $H-Y$ of size $\nu(H-Y)$ missing $d$.
\end{proof}

\subsection{The static chain}

\begin{proposition}[Static window chain]\label{prop:chain}
In the ko game with passes under positional superko, let $F(S)$ depend only on $|S|$. Define the static window chain: each window $W_j$ is played as Undirected Vertex Geography with fresh history, with pendants at $E_A$, $E_D$ and, for the player $g$ favours on each layer, a pendant at every vector of that layer whose pass wins with \emph{fresh} history in the neighbouring window. The pendant sits on the copy from which the pass is made: for an A pass at $S$, on $S$ as a vertex of $W_{|S|}$; for a D pass at $T$, on $T$ as a vertex of $W_{|T|-1}$. Then the winner of the game equals the winner of the static chain from the same start. If $E$ and $g$ are decidable in space $\poly(n)$, the winner is decidable in space $\poly(n)$.
\end{proposition}

The game starts with no pass just made. If it starts right after a pass, the player to move may in addition end the game at once with outcome $F(S_0)$, an extra exit at the start vertex only; the proof is unchanged.

\begin{proof}
Order the windows along the one-way links (Lemma~\ref{lem:oneway}) and induct from the windows without outgoing links. Write $\widetilde W_j$ for $W_j$ with the static pendants. The claim for $W_j$: \emph{for every set $X$ of dead vectors on its entry layer (dead vectors are always the passer's targets) and every start in $W_j$, the game played from there has the value of Undirected Vertex Geography on $\widetilde W_j-X$.}

\emph{A's pass exits.} A's pass at $S\in\Lambda_j$ hands D the move at $S$ in $W_{j-1}$, with dead set $X_S$, the vectors of $\Lambda_j$ other than $S$ visited in $W_j$ before. These are A's earlier turn vectors in $W_j$; $\Lambda_j$ was not visited before $W_j$. By the claim for $W_{j-1}$ the pass wins iff D, moving first at $S$, loses Undirected Vertex Geography on $\widetilde W_{j-1}-X_S$, which by the matching criterion holds iff $S\in\GD(\widetilde W_{j-1}-X_S)$. Let $Z_j=\Lambda_j\cap\GD(\widetilde W_{j-1})$ be A's static pass pendants.
\begin{itemize}
\item[(i)] If the pass at $S$ wins with dead set $X_S$, it wins with no dead set: deleting top-layer vertices of $W_{j-1}$ other than $S$ removes only moves of A (D never enters the top layer of $W_{j-1}$), so it cannot turn a D loss into a D win. So A's real pass exits are a subset of A's static ones.
\item[(ii)] If A passes at the first vector of $Z_j$ at which he is to move, the pass is real: then $X_S\cap Z_j=\emptyset$, that is, $X_S\subseteq\Lambda_j\cap(\GA\cup\GC)(\widetilde W_{j-1})$, a subset of one side of the bipartite graph $\widetilde W_{j-1}$, and by Lemma~\ref{lem:ge-delete} $S\in\GD(\widetilde W_{j-1})$ stays in $\GD(\widetilde W_{j-1}-X_S)$.
\end{itemize}

\emph{D's pass exits (mirror).} D's pass at $T\in\Lambda_{j+1}$ hands A the move at $T$ in $W_{j+1}$, with dead set $Y_T$, the vectors of $\Lambda_{j+1}$ other than $T$ visited in $W_j$ before (D's earlier turn vectors in $W_j$). By the claim for $W_{j+1}$ the pass wins for D iff A, moving first at $T$, loses Undirected Vertex Geography on $\widetilde W_{j+1}-Y_T$, iff $T\in\GD(\widetilde W_{j+1}-Y_T)$. Let $Z'_{j+1}=\Lambda_{j+1}\cap\GD(\widetilde W_{j+1})$ be D's static pass pendants.
\begin{itemize}
\item[(i$'$)] Deleting bottom-layer vertices of $W_{j+1}$ other than $T$ removes only moves of D (A never enters the bottom layer of $W_{j+1}$), so D's real pass exits are a subset of D's static ones.
\item[(ii$'$)] If D passes at the first vector of $Z'_{j+1}$ at which he is to move, then $Y_T\subseteq\Lambda_{j+1}\cap(\GA\cup\GC)(\widetilde W_{j+1})$, one side of $\widetilde W_{j+1}$, and by Lemma~\ref{lem:ge-delete} $T$ stays in $\GD(\widetilde W_{j+1}-Y_T)$: the pass is real.
\end{itemize}

\emph{Conclusion.} Let a player win the static game on $\widetilde W_j-X$; without loss of generality his strategy takes each of his pass exits at the first chance. In the real game his own pass exits, so taken, are real ((ii) or (ii$'$)), and the opponent's real pass exits are a subset of the opponent's static ones ((i$'$) or (i)), so the same strategy wins. Both kinds of exit occur in one window only in the start window with $g(j)$ an A-win and $g(j+1)$ a D-win; the argument is the same. Entry dead sets $X$ lie on the entry layer and a window's exits are on the other layer (or, in the start window, $X=\emptyset$), so $X$ never interferes with the exit argument; the game inside $W_j$ with the exits fixed is Undirected Vertex Geography on $\widetilde W_j-X$.

\emph{Complexity.} The chain has at most $n+2$ windows. Membership in a static pendant set is ``$S\in\GD(\widetilde W)$'' for the next window, which is decided in space $\poly(n)$ by the matching computation in the proof of Theorem~\ref{thm:ko}(a), with the pendant predicate as the oracle for $E$, recursively. The recursion has depth at most $n+2$ and each level uses space $\poly(n)$, so the space is $\poly(n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pass}]
Under the hypotheses the Go game is a ko game with passes (Definition~\ref{def:passgame}), and by Lemma~\ref{lem:equal} its outcome $F$ depends on $|S|$ only, through a threshold $g$. Proposition~\ref{prop:chain} gives the space bound.
\end{proof}

Hearn \cite[p.~122]{hearn06} and Demaine and Hearn \cite[\S4.5]{dh09} state $\EXPTIME$ for all-ko dynamics; Theorem~\ref{thm:ko} gave $\PSPACE$ under tightness, and Theorem~\ref{thm:pass} removes the pass part of tightness.

\begin{remark}[Outside the model]\label{rem:passmodel}
The model of Proposition~\ref{prop:chain} and Theorem~\ref{thm:pass} is $n$ disjoint simple kos with fixed surrounds under positional superko. Outside it are coupled kos (Example~\ref{ex:coupled}), reversible elements that are not kos, situational superko, under which a pass adds a situation to the record, and scoring rules under which kos have unequal values. For the last: if $F(S)$ is a weighted threshold $\sum_ic_iS_i\ge\theta$ with unequal $c_i$, a layer can be crossed downwards at some vectors and upwards at others, the token can re-enter a window it has left with that window's earlier history dead on both layers, and Lemma~\ref{lem:ge-delete} does not cover that. By Lemma~\ref{lem:equal} this does not arise for simple kos with fixed surrounds under area scoring of the board as it stands. Scoring with removal of dead stones by agreement, as in \cite[\S2]{bc26}, is outside the formal game.
\end{remark}

\section{Two-way edges and short capture cycles}\label{sec:cycles}

The routes that remain open need a reversible element other than a simple ko (Section~\ref{sec:routes}). This section and the next collect what positional superko allows locally. Everything in them is a fact about the position graph, whose edges are plays; under positional superko a play also needs a new whole-board position, which the position graph ignores.

\subsection{Two-way edges}\label{sec:twoway}

In this subsection $b$ and $b'$ denote boards and $p,q$ colours. A \emph{play} of colour $p$ places a $p$ stone on an empty point, removes the opponent's chains without liberties and then, in PSK-TT only, removes $p$'s own chains without liberties; in PSK-NS a play after which $p$'s own chain has no liberty is illegal (Section~\ref{sec:rules}). Passes are not plays.

\begin{lemma}[Two-way edges]\label{lem:R}
Let $b\neq b'$ be boards, let a play of colour $p$ turn $b$ into $b'$ and a play of colour $q$ turn $b'$ into $b$.
\begin{itemize}
\item[(a)] If $p\neq q$ (in PSK-NS this is forced), there are adjacent points $x,y$ such that $b$ has $x$ empty and a one-stone $q$ chain at $y$, $b'$ has $y$ empty and a one-stone $p$ chain at $x$, the $p$ play is at $x$ and captures exactly the stone at $y$, and the $q$ play is at $y$ and captures exactly the stone at $x$: a simple ko capture pair.
\item[(b)] $p=q$ is impossible in PSK-NS. In PSK-TT it happens only as the two-stone-suicide pair: $p$ plays $x$ capturing nothing (and not suicide), then $p$ plays an adjacent point $y$, and the chain $\{x,y\}$ has no liberty and is removed (or the same pair seen from $b'$).
\end{itemize}
\end{lemma}

\begin{proof}
Write $b_r$ for the set of stones of colour $r$ on $b$. A play of colour $p$ at $x$ never adds stones of the other colour and adds at most the stone at $x$: $b'_p\subseteq b_p\cup\{x\}$, and $b'_r\subseteq b_r$ for $r\neq p$. $b'$ is the result of the $p$ play and $b$ the result of the $q$ play, so neither has a chain without a liberty; the steps ``a capture gives $x$ a liberty'' and ``a suicide removes the chain of the new stone'' below use this.

(a) $p\neq q$. From the two plays, $b_p\subseteq b'_p\subseteq b_p\cup\{x\}$ and $b'_q\subseteq b_q\subseteq b'_q\cup\{y\}$. Let $C$ be the $q$ stones captured by the $p$ play and $C'$ the $p$ stones captured by the $q$ play. If the $p$ play were a suicide removing $x$, then it captured nothing (a capture gives $x$ a liberty), so it would be a single-stone suicide ($b'=b$, excluded) or a multi-stone one, which makes $b'_p\subsetneq b_p$, against $b_p\subseteq b'_p$. So the $p$ play removes no own chain, and likewise the $q$ play. Then $b'_p=b_p\cup\{x\}$ and $b_p=b'_p\setminus C'$, so $C'=\{x\}$; $b'_q=b_q\setminus C$ and $b_q=b'_q\cup\{y\}$, so $C=\{y\}$. The $p$ play at $x$ captures exactly the stone at $y$, which is therefore a one-stone chain adjacent to $x$; symmetrically for the $q$ play. In PSK-NS case (b) cannot occur, so $p\neq q$ is forced.

(b) $p=q$; let $r$ be the other colour. Both plays capture nothing ($b'_r\subseteq b_r\subseteq b'_r$). In PSK-NS there is no suicide, so $b'_p=b_p\cup\{x\}$ and $b_p=b'_p\cup\{y\}$, impossible since both are strict increases. In PSK-TT a play without capture either keeps its stone ($|b'_p|=|b_p|+1$) or removes the chain of the new stone, which then has at least two stones (a one-stone suicide recreates the board), so $|b'_p|\le|b_p|-1$. The two plays change the number of $p$ stones in opposite directions, so one is the plain placement at $x$ and the other a suicide; $b_p=(b_p\cup\{x\}\cup\{y\})\setminus\mathrm{chain}(y)$ forces $\mathrm{chain}(y)=\{x,y\}$.
\end{proof}

\paragraph{Consequences.} The undirected paths of Lemma~\ref{lem:path} (edges traversed forwards and backwards by opposite players) are paths of single-stone capture pairs at adjacent points (Lemma~\ref{lem:R}(a)). When these captures form disjoint simple kos with fixed surrounds, a clock whose forcing comes from Lemma~\ref{lem:path} is made of simple kos, and if the family is tight with polynomial-space exits, Theorem~\ref{thm:ko} puts the whole game in $\PSPACE$. Lemma~\ref{lem:R}(a) alone does not give that structure: capture pairs can be coupled through shared liberties (Example~\ref{ex:coupled}), and then Lemma~\ref{lem:uvg} and Theorem~\ref{thm:ko} do not apply as stated. In PSK-NS every $2$-cycle of the position graph is such a capture pair, so any other reversible element is a cycle of length at least $3$ (Bl\"aser and Czerner's 4-move cycle has length $4$); in PSK-TT the two-stone-suicide pair of (b) is a further $2$-cycle. In PSK-NS a ``private'' reversible variable ((N1) in Section~\ref{sec:routes}) is never a single move in each direction: it is a macro of at least two plays, as stone counting already showed there.

\begin{example}[Coupled kos]\label{ex:coupled}
On the $5\times7$ board below, with suicide forbidden and the rest of the board fixed, the plays that undo each other are the simple-ko captures Black at $c3$ (capturing $d3$) and White at $d3$ (capturing $c3$), and White at $f3$ (capturing $e3$) and Black at $e3$ (capturing $f3$). The two kos are coupled through the adjacency of $d3$ and $e3$. Once Black holds the first ko, the Black stone at $e3$ has the second liberty $d3$, and White's play at $f3$ is a suicide; once White holds the second ko, the White stone at $d3$ has the second liberty $e3$, and Black's play at $c3$ is a suicide. Reading the points $c3,d3,e3,f3$ in this order, the two-way edges form the path $\mathrm X{\cdot}\mathrm X{\cdot}$ -- ${\cdot}\mathrm O\mathrm X{\cdot}$ -- ${\cdot}\mathrm O{\cdot}\mathrm O$, and the fourth product state $\mathrm X{\cdot}{\cdot}\mathrm O$ is not reachable. So the reachable states form a three-valued counter, not a $2\times2$ product, and Lemma~\ref{lem:uvg} and Theorem~\ref{thm:ko} do not apply as stated.
\begin{center}
\begin{tikzpicture}[scale=0.45,every node/.style={font=\scriptsize}]
\draw[gray!60] (1,1) grid (7,5);
\wst{3}{4}\bst{4}{4}\wst{5}{4}\bst{6}{4}
\wst{2}{3}\wst{4}{3}\bst{5}{3}\bst{7}{3}
\wst{3}{2}\bst{4}{2}\wst{5}{2}\bst{6}{2}
\foreach \c/\l in {1/a,2/b,3/c,4/d,5/e,6/f,7/g}{\node at (\c,0.15) {\l};}
\foreach \r in {1,...,5}{\node at (0.15,\r) {\r};}
\end{tikzpicture}
\end{center}
\end{example}

\subsection{Conventions for capture cycles}\label{sec:conv}

From here on, and in Section~\ref{sec:exchange}, the rule is PSK-NS. The board is an $h\times w$ grid with $h,w\ge2$; a $1\times n$ board is mentioned only where it behaves differently. The grid graph is bipartite, so no three points are pairwise adjacent. A \emph{position} is a board in which every chain has a liberty. A \emph{play} is as above: place a stone, remove the opponent's chains without liberties; a play whose own chain then has no liberty is illegal. In this section and the next ``legal'' means ``not suicide''; under positional superko a play also needs a new whole-board position. A \emph{cycle} is a closed walk $P_0\to P_1\to\dots\to P_{L-1}\to P_0$ through $L$ distinct positions, each step a play of either colour; the colours need not alternate, since a gadget's cycle is traversed while other moves of the game are made elsewhere. The statements from Proposition~\ref{prop:c3} to Lemma~\ref{lem:allcap} concern whole-board cycles; a gadget cycle interleaved with moves that change the liberties of chains touching its points is outside them. The \emph{word} of a cycle is the sequence of colours of its plays, read cyclically. A \emph{simple-ko capture} is a play of the shape of Lemma~\ref{lem:R}(a): it captures exactly one stone, and its own stone is then a one-stone chain whose only liberty is the captured point. A cycle is \emph{ko-composite} if every play in it is a simple-ko capture. We write $x\sim y$ when the points $x,y$ are adjacent, $\lib_P(K)$ for the set of liberties of the chain $K$ in the position $P$, and $P\cdot m$ for the position after the play $m$ at $P$.

\emph{Counting.} Along a cycle, for each colour, the number of plays equals the number of stones of that colour captured: stones leave the board only by capture, and the position returns. This is the stone counting behind (N1) in Section~\ref{sec:routes}.

\subsection{Cycles of length 3}

\begin{proposition}[Cycles of length 3]\label{prop:c3}
Let $P_0\to P_1\to P_2\to P_0$ be a cycle whose plays have colours Black, Black, White in this order (every $3$-cycle is of this kind up to rotation and exchange of colours: a one-colour word is impossible by Counting). Then there are points $u\sim s\sim t$ with $u\not\sim t$ such that
\begin{itemize}
\item[(a)] White's play is at $u$ and captures exactly the two black stones at $s$ and $t$, which in $P_2$ form one chain whose only liberty is $u$;
\item[(b)] in $P_0$ the points $s,t$ are empty and $u$ carries a one-stone white chain $U$ whose only liberty is $s$;
\item[(c)] every neighbour of $u$ other than $s$ is a black stone or off the board; every neighbour of $s$ other than $u,t$, and every neighbour of $t$ other than $s$, is a white stone or off the board (in all three positions: they differ only at $u,s,t$);
\item[(d)] Black's plays are at $s$ and $t$; the play at $s$ captures exactly $U$ and the play at $t$ captures nothing. The cycle is in one of two orders, (i) $s$ then $t$, (ii) $t$ then $s$, and the cycle in the other order through $P_0$ also exists;
\item[(e)] $u,s,t$ are collinear.
\end{itemize}
\end{proposition}

So every $3$-cycle is the shape known in Go as sending two, returning one. The proof, a case analysis, is in Appendix~\ref{app:cycles}.

\begin{corollary}[The rescue]\label{cor:rescue}
In the situation of Proposition~\ref{prop:c3}, on a board with $h,w\ge2$:
\begin{itemize}
\item[(1)] In $P_0$ the white play at $s$ is legal and captures nothing; the white chain $M$ that then contains $u$ and $s$ has at least two liberties, one of which is $t$.
\item[(2)] In the resulting position the black play at $t$ is illegal (suicide) and $s$ is occupied: Black can no longer capture $U$ at $s$, and the black chains next to $u$ can no longer regain the liberty $u$ by capturing $U$, for as long as $M$ stays on the board.
\item[(3)] In order (ii), the intermediate position $P_1$ (white $U$ at $u$, black stone at $t$, $s$ empty) has both $U$ and the stone at $t$ in atari at $s$; White, if on move, captures the stone at $t$ by playing $s$.
\end{itemize}
\end{corollary}

The proof is in Appendix~\ref{app:cycles}. On a $1\times n$ board $s$ has only the neighbours $u$ and $t$, $M=\{u,s\}$ has the single liberty $t$, and the rescue is a self-atari; the corollary needs two dimensions.

\paragraph{Meaning for private variables.} Read the cycle as a black-owned bit: $x=1$ in $P_1$ of order (i) (black stone at $s$), $x=0$ in $P_0$ (white $U$ at $u$); ``set'' is the play at $s$, and ``reset'' is the play at $t$ followed by White's capture at $u$. By Proposition~\ref{prop:c3} every private variable with a $3$-move cycle is this one. By Corollary~\ref{cor:rescue} the opponent can delete it whenever it is at $0$ and he has a move to spare: one play that leaves the rescued chain $M$ with at least two liberties, after which Black cannot capture $U$ at $s$ while $M$ stands. Whether $M$ can later be attacked (with exactly two liberties, $t$ and another, it may be) is not addressed. After a reset from $(P_1,R)$, with $R$ the rest of the board, Black cannot set again at once, since the set would recreate $(P_1,R)$, which is illegal under positional superko; so the bit \emph{is} at $0$ with White to move unless Black's intervening move forces White's reply. Replays on a real board are listed in Appendix~\ref{app:checks}.

\subsection{Cycles of length 4 with alternating colours}

\begin{proposition}[Alternating 4-cycles]\label{prop:c4}
There is no cycle $P_0\to P_1\to P_2\to P_3\to P_0$ of four distinct positions whose plays have colours Black, White, Black, White and in which both white plays capture. (By colour symmetry: none in which both black plays capture.) If the positions are not required to be distinct, the only closed walks of this kind with $P_2\neq P_0$ have $P_3=P_1$, and then both exchanges are captures of single stones in two capture pairs $(a,x')$ and $(c,x)$: Black's play at $a$ captures the white stone at $x'$ and White's play at $x$ captures the black stone at $c$, and conversely from $P_2$ (the shape of a double ko, three positions $P_0$ -- $P_1$ -- $P_2$).
\end{proposition}

The proof is in Appendix~\ref{app:cycles}. The alternating $4$-cycles that do exist (Bl\"aser and Czerner's 4-move cycle \cite[Constr.~5.3]{bc26}, and the shape known in Go as eternal life) have captures $0,0,2,2$ in cyclic order; so has every alternating $4$-cycle found by the computer searches of Appendix~\ref{app:checks}.

\begin{lemma}[A parry that keeps the chain is a capture]\label{lem:parry}
Let a white chain $G$ have exactly one liberty, and let White make a play after which the chain containing the stones of $G$ has at least two liberties (such a play \emph{answers an atari on $G$}). Then either the play captures a black chain adjacent to $G$, or its stone belongs to that chain (the liberties of a chain are the empty points next to it; a new one appears only where an adjacent stone is removed or where the chain itself grows). In the second case the stone stays in the chain of $G$ for as long as that chain is on the board. Consequently, in a cycle during which the chain of $G$ is never captured, every white play that answers an atari on $G$ is a capture.
\end{lemma}

\begin{corollary}[No two-exchange toggle by ataris]\label{cor:toggle}
Call a \emph{toggle} two positions $T\neq T'$, Black to move at both, with black plays $m_T,m_{T'}$ and white replies $r_T,r_{T'}$ such that $T\cdot m_T\cdot r_T=T'$ and $T'\cdot m_{T'}\cdot r_{T'}=T$. If each $m$ is an atari on a white chain that is never captured and each $r$ is the reply that saves it, then both replies are captures (Lemma~\ref{lem:parry}), and by Proposition~\ref{prop:c4} the intermediate positions coincide: the toggle is a double ko, all of whose plays are simple-ko captures. A toggle through four distinct positions therefore needs a reply that captures nothing (a ``slow'' threat parried by a placement, as White's first move in Bl\"aser and Czerner's 4-move cycle): this need comes from Proposition~\ref{prop:c4} alone, and Lemma~\ref{lem:parry} adds that such a reply does not answer an atari on a surviving chain.
\end{corollary}

\subsection{Cycles in which every play captures, and pre-emption}

\begin{lemma}[Cycles in which every play captures]\label{lem:allcap}
If every play of a cycle captures at least one stone, then the cycle has equally many black and white plays, every play captures exactly one stone, and every stone placed during the cycle is a one-stone chain from its placement to its capture (so it never has a neighbour of its own colour).
\end{lemma}

\begin{proof}
With $a$ black and $b$ white plays, the black plays capture at least $a$ white stones, and exactly $b$ are captured (Counting): $b\ge a$; symmetrically $a\ge b$; so every play captures exactly one stone. A captured stone is a one-stone chain when captured, and chains never split.
\end{proof}

Whether every such cycle consists of simple-ko captures is not proved; it holds for every cycle found by the searches of Appendix~\ref{app:checks}.

\begin{lemma}[Pre-emption]\label{lem:preempt}
Let $p$ be an empty point of a position $P$. A white play at $p$ is illegal exactly when every neighbour of $p$ is occupied or off the board, every white chain next to $p$ has $p$ as its only liberty, and no black chain next to $p$ has $p$ as its only liberty. In particular, if Black has at $p$ a play that captures nothing and leaves some white chain $Y$ next to $p$ with at least two liberties (a quiet placement, not an atari on $Y$), then White's play at $p$ is legal and its chain has at least two liberties (those of $Y$ other than $p$). So the black plays that White cannot make first are of two kinds: ($\alpha$) all neighbours of $p$ are black or off the board (the new stone joins the chains around it, and can leave the board only together with all of them); ($\beta$) the play captures every white chain next to $p$ and $p$ has no empty neighbour.
\end{lemma}

\section{Forced exchanges and the Hypercube Game}\label{sec:exchange}

The rule is PSK-NS, with the conventions of Section~\ref{sec:conv}.

\subsection{Forced exchanges}

\begin{lemma}[A forced exchange into a visited position]\label{lem:forced}
Under positional superko let $Q$ be the current position with Black to move and history $H$, let $m$ be a legal black play and $r$ a white play at $Q\cdot m$. If $Q\cdot m\cdot r\in H$, then $r$ is illegal. So if every white move at $Q\cdot m$ other than $r$ loses, Black wins by playing $m$; and a black play that itself produces a position of $H$ is illegal.
\end{lemma}

The lemma is the rule itself. For a player who moves twice in a row by a threat and its forced reply it is, provided the threat's own position $Q\cdot m$ is not in $H$, the revisit rule of Bl\"aser and Czerner's Hypercube Game: a move of the token onto an already visited vertex wins for the player that the revisited vertex names \cite[\S4.3, p.~13]{bc26}. The proviso has no counterpart in the Hypercube Game.

\begin{corollary}[The $3$-cycle bit]\label{cor:bit}
Let a black-owned bit as in Section~\ref{sec:cycles} have a reset that is a threat with the single parry $u$: in the position after Black's play at $t$, every white move other than the capture at $u$ loses. Write $(x,R)$ for the position with the bit at $x$ and the rest of the board $R$, and $(P_2,R)$ for the position after the play at $t$.
\begin{itemize}
\item[(1)] Set at $(0,R)$ is legal iff $(1,R)$ is unvisited; it ends Black's turn.
\item[(2)] Reset at $(1,R)$, when $(P_2,R)$ is unvisited: if $(0,R)$ is visited, every white reply loses; otherwise the bit goes to $0$ and Black moves again. If $(P_2,R)$ is visited, the reset is illegal.
\item[(3)] Hence after Black's set at $(0,R)$, if $(P_2,R)$ is unvisited, White loses if he passes; more generally White must not leave Black on move at any $(1,R')$ with $(0,R')$ visited and $(P_2,R')$ unvisited.
\end{itemize}
$(P_2,R)$ can be visited before, for example if the bit was set earlier in order (ii) with the same rest $R$, or if the input history contains it.
\end{corollary}

\begin{proof}
(1) and the last sentence of (2) are the rule of positional superko applied to the plays at $s$ and at $t$. The rest of (2) is Lemma~\ref{lem:forced} with $m$ the play at $t$ and $r$ the capture at $u$, which leads to $(0,R)$. (3): after the set and a white pass, Black is on move at $(1,R)$ with $(0,R)$ visited, and (2) applies.
\end{proof}

A replay on a real board, including a legal line in which the reset is illegal because $(P_2,R)$ was visited, is listed in Appendix~\ref{app:checks}.

\subsection{A reading of the Hypercube Game (not a reduction)}\label{sec:reading}

An instance of Bl\"aser and Czerner's Hypercube Game \cite[\S4.3, p.~13]{bc26} has vertices $(p,b)\in\{\mathrm B,\mathrm W\}\times\{0,1\}^n$; the player named by $p$ moves the token along an edge that changes the player symbol or one bit, the edges are given by a circuit, a move onto a visited vertex wins for the player that this vertex names, and a player with no move loses. The Hypercube Game with empty history is $\EXPSPACE$-hard \cite[Thms.~3.10, 6.17, 4.4]{bc26}, which we use as stated. Its vertices, moves and revisit rule have the Go readings under positional superko of Table~\ref{tab:dict}. This is an observation about what a construction would need, not a reduction.

\begin{table}[t]
\centering\small
\begin{tabular}{>{\raggedright}p{6.4cm}>{\raggedright\arraybackslash}p{8.2cm}}
\toprule
Hypercube Game & Go position under positional superko\\
\midrule
player symbol $p$ & state of one decisive ko: $p$ is the player who has to retake it\\
change of $p$ into an unvisited vertex & the ko capture (the only tempo move a player can afford)\\
change of $p$ into a visited vertex: the other player wins & the ko capture is illegal, the ko is lost\\
change of a bit by the current player, vertex unvisited & a forced exchange (threat, single parry) in a gadget\\
change of a bit into a visited vertex: the current player wins & Lemma~\ref{lem:forced} (needs the threat's own position unvisited)\\
absent edge & the gadget move is not a threat at this configuration, so the opponent wins the ko\\
no move: the current player loses & no threat and no legal ko capture\\
\bottomrule
\end{tabular}
\caption{A reading of the Hypercube Game of \cite[\S4.3]{bc26} in terms of Go under positional superko; not a reduction.}\label{tab:dict}
\end{table}

What this reading needs from the board: (H1) a ko whose loss decides the game, with gadget threats that outrank it; (H2) for each bit a gadget whose owner flips it \emph{in sente in both directions} (a toggle in the sense of Corollary~\ref{cor:toggle}), since a flip that costs a tempo cannot be played while the ko is open; (H3) the edge circuit realised by liberties, so that a gadget move is a threat exactly at the allowed configurations; (H4) wiring in the plane. In the hard instances every gadget is entered by Black, and White's moves are mostly inside White-decision gadgets \cite[p.~14]{bc26}; the memory gadget's second transition also swaps the player. So most bits would be Black-owned.

\begin{proposition}[A ko fight with $3$-cycle bits is short]\label{prop:short}
Consider the abstract game on vertices $(p,x,y)$, $x\in\{0,1\}^n$ Black's bits, $y\in\{0,1\}^m$ White's bits, in which the player $p$ may reset one of his bits that is $1$ if a guard predicate allows it (he wins if the new vertex is visited, else moves again), or change $p$ if the new vertex is unvisited, and loses if he can do neither; bits are never set (a set costs a tempo, Corollary~\ref{cor:bit}(1), and the opponent then wins the ko). Every play has at most $n+m$ resets and at most $2(n+m+1)$ changes of $p$. So with guards decidable in polynomial space the winner is decidable in polynomial space.
\end{proposition}

\begin{proof}
$(x,y)$ only decreases, so it takes at most $n+m+1$ values along a play, and each vertex $(p,x,y)$ is entered at most once by a change of $p$.
\end{proof}

Proposition~\ref{prop:short} is about the architecture, not about Go. With a decisive ko the $3$-cycle bits of Section~\ref{sec:cycles} are consumable threats, and a ko-fight architecture needs toggles (H2).

\paragraph{Search for toggles.} A computer search over small windows (Appendix~\ref{app:checks}) looked for toggles among the alternating capture cycles that are not ko-composite, in a local model in which capturing any wall chain wins and slow threats count. It found none; in no $4$-cycle are both exchanges forced. This is evidence, not a proof, that small toggles do not exist beyond the double ko.

\subsection{Where the remaining route stands}\label{sec:standing}

With private reversible variables the no-repetition rule need not be made vacuous by a clock: it can be the intended semantics of the source game, as in Robson's superko versions of the Stockmeyer--Chandra games \cite{rob84} (as reported in \cite[\S6.3]{hearn06}). Capture cycles that are not kos are the candidates for such variables. There are three ways to use capture-cycle bits, and each stops as follows.
\begin{enumerate}
\item \emph{Free tempo (no ko).} The $3$-cycle bit has the semantics of Corollary~\ref{cor:bit}, which is the right kind for a no-repeat game: a pass after the opponent's set loses by itself, when the reset's own position is unvisited. But a bit at $0$ is exposed: the opponent deletes it with one play that leaves the rescued chain with at least two liberties (Corollary~\ref{cor:rescue}). Whether longer cycles escape is open. Lemma~\ref{lem:preempt} shows that a quiet placement next to an enemy chain can be pre-empted, but most steps of real cycles are of neither that kind nor ($\alpha$), ($\beta$): in a computer census of the $4$-cycles with word Black, Black, Black, White (Appendix~\ref{app:checks}), $72$, $760$, $756$ and $5976$ of them on the $3\times3$, $2\times5$, $3\times4$ and $2\times6$ boards have no quiet-placement step; each of these still has a step that White can pre-empt with a chain of at least two liberties, but on the $1\times8$ board $90$ of $322$ have none. Nor is it proved that a deletion is permanent, since the rescued chain may have only two liberties. If deletions are permanent, they make earlier positions unreachable, much like a tempo-costing history reset available to both players, the case left open after Lemma~\ref{lem:o3c}. This is an analogy, not an instance: deletions are bounded by the opponent's bits at $0$, each removes a variable, and each is available only at $0$. A reduction on this route needs a source game that stays hard when each player may, for a tempo, delete an opponent's variable that is at $0$. No such game is known to us.
\item \emph{Decisive ko (the reading of Section~\ref{sec:reading}).} Tempo moves disappear, so deletions do too; but then bits must be toggles. Toggles by ataris do not exist in two exchanges (Corollary~\ref{cor:toggle}); the one exception, the double ko, is a pair of coupled kos, all of whose moves are ko captures, and whether Theorem~\ref{thm:ko} extends to coupled kos is open (Section~\ref{sec:open}). The computer search found no toggle, slow threats included, in the windows searched. With $3$-cycle bits the fight is polynomially short (Proposition~\ref{prop:short}).
\item \emph{Every move a capture}, as in a chain of mutual ataris in which each move rescues a chain in atari by capturing. Then every local cycle has only single-stone captures by one-stone chains (Lemma~\ref{lem:allcap}); every such cycle found is ko-composite, which is the all-ko world: Theorem~\ref{thm:ko}, and Theorem~\ref{thm:pass} for disjoint kos; coupled kos are open.
\end{enumerate}
Not addressed at all: the bookkeeping of decisive captures for many critical chains (which capture ends the game when both sides own several), the edge circuit (H3) and planar wiring (H4). The exact open steps (S1)--(S3) are stated in Section~\ref{sec:open}.

\section{Open problems}\label{sec:open}

\begin{enumerate}
\item \emph{Position and explicit history.} Is Go with positional or situational superko $\EXPSPACE$-complete, or even $\EXPTIME$-hard, when only the position, or the position with a polynomially long explicit history, is given \cite[p.~4]{bc26}? Theorems~\ref{thm:ko}, \ref{thm:reset} and~\ref{thm:pass} and Section~\ref{sec:clocks} say which constructions cannot reach $\EXPTIME$; the open sub-steps (K1), (K2) and (N1)--(N4) of Section~\ref{sec:routes}, and (S1)--(S3) below, say what the surviving ones need.
\item \emph{A toggle} (S1). Under PSK-NS, are there positions $T\neq T'$, Black to move at both, and black threats with a single parry each, leading $T\to T'$ and $T'\to T$ through four distinct positions, such that neither side has another threat at $T$ or $T'$? By Corollary~\ref{cor:toggle} one of the two parries must be a placement that captures nothing. A proof that none exists would close only the two-exchange case of the ko-fight architecture of Section~\ref{sec:standing}, since (H2) allows a flip in sente to take several threat--parry exchanges and to coexist with other harmless threats.
\item \emph{Deletions} (S2). What is the complexity of the free-tempo game with deletions of Section~\ref{sec:standing}: bits with the rules of Corollary~\ref{cor:bit} for both players, win terms given by liberties, and the extra move ``delete an opponent's bit that is at $0$''?
\item \emph{Cycles in which every play captures} (S3). Is every such cycle ko-composite? Lemma~\ref{lem:allcap} gives single captures only.
\item \emph{Coupled kos.} Does Theorem~\ref{thm:ko}(a) extend to tight families whose reversible moves are all two-way edges, when the kos are coupled through shared liberties as in Example~\ref{ex:coupled}? By Lemma~\ref{lem:R}(a) each two-way edge is a Black capture that raises the difference of the numbers of black and white stones by $2$ in one direction and a White capture that lowers it by $2$ in the other, so under strict alternation that difference fixes the mover, as the Hamming weight does in Lemma~\ref{lem:layers}. This suggests Undirected Vertex Geography on the boards whose difference is $d_0$ or $d_0+2$, $d_0$ its value at the start, with the matching criterion and the algorithm of Input~\ref{inp:fgt}; we have not written out or checked this.
\item \emph{A suicide-closed reversible gadget.} Is there a 4-move cycle, or any reversible gadget with a parity function, whose only in-gadget transitions under suicide-allowed play are the intended ones? Remark~\ref{rem:repair} excludes small interiors only. Such a gadget would make the New Zealand reduction work for all Static Geography instances.
\item \emph{Fewer kos under NSSK.} Does an exact NSSK history writer exist with two or three ko gadgets, under a layer rule that reads more context than the forms searched in Lemma~\ref{lem:nssk}(c)?
\item \emph{Geography on cycles with a DNF-forbidden set.} Is geography on a product of 4-move cycles, with a forbidden set given as a union of polynomially many subcubes, hard for any class above $\PSPACE$?
\end{enumerate}

\paragraph{Acknowledgment and AI assistance.}
Under the author's direction, AI assistants (Anthropic's Claude) developed the arguments, drafted this paper, and searched for precedents.

\appendix

\section{Proof of Proposition~\ref{prop:capture}}\label{app:capture}

\paragraph{Filler.} The filler is fixed as two-eyed groups whose eyes are single points, with Black's and White's filler area differing by at most one point; for example, the padding can be a Black and a White strip of equal width, at least $3$, with identical single-point eye patterns, and since the corridor length is free the padding width can be taken even. The walls of \cite[Fig.~7a]{bc26} have both properties: their only empty points outside the gadget interiors and the win groups are four single-point eyes, and every row is area-balanced there (85 Black and 85 White points in all), so added cycle, ko and corridor rows keep the balance. Hence $\Delta_f\le1$. This replaces the stone balance of \cite[Constr.~5.5]{bc26} (``differs by at most one stone'', p.~16), which bounds neither eyes nor eye sizes.

\paragraph{Geometry.} Take $X=$ Black; the White case is the mirror image (columns $c\leftrightarrow11-c$ of the lower part, colours swapped). Use coordinates (row, column) on the lower part of \cite[Fig.~7]{bc26}, rows $1$--$5$ from the top and columns $1$--$10$ (Figure~\ref{fig:win}). Let $R$ be the set of points of White's win group: the block of rows $2$--$4$, columns $2$--$5$, with its liberty $(3,4)$, and the width-one corridor above $(2,2)$, flanked by Black stones on both sides and closed at the top by Black. This is how \cite[Constr.~5.4]{bc26} enlarges the win groups (``extend upwards''). $R$ is bounded by Black's outer group, which has two eyes and contains the corridor walls, column $1$, row $1$ columns $3$--$5$ and row $5$ columns $1$--$5$, and by Black's win group (columns $6$--$9$). Once Black has a stone on a \emph{$\times$ point} $(2,5)$ or $(4,5)$, which joins its win group to the outer group, every point of $R$ is adjacent to this living chain except the capture point $(3,4)$ and the interior point $(3,3)$. $(3,4)$ is adjacent to the \emph{join points} $(2,4)$, $(4,4)$ (next to the outer group) and $(3,5)$ (next to the win group); $(3,3)$ is adjacent to $(3,4)$ and to $(2,3)$, $(4,3)$, $(3,2)$, which touch the outer group. For a White capturer the $\times$ points are $(2,6)$, $(4,6)$, the exceptions $(3,7)$, $(3,8)$, and the join points $(2,7)$, $(4,7)$, $(3,6)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.42,every node/.style={font=\scriptsize}]
\draw[gray!60] (1,1) grid (10,5);
\foreach \c in {1,3,4,5,9}{\bst{\c}{5}}
\foreach \c in {2,6,7,8,10}{\wst{\c}{5}}
\foreach \c in {1,6,7,8,9}{\bst{\c}{4}}
\foreach \c in {2,3,4,5,10}{\wst{\c}{4}}
\foreach \c in {1,6,8,9}{\bst{\c}{3}}
\foreach \c in {2,3,5,10}{\wst{\c}{3}}
\foreach \c in {1,6,7,8,9}{\bst{\c}{2}}
\foreach \c in {2,3,4,5,10}{\wst{\c}{2}}
\foreach \c in {1,2,3,4,5}{\bst{\c}{1}}
\foreach \c in {6,7,8,9,10}{\wst{\c}{1}}
\foreach \r/\y in {1/5,2/4,3/3,4/2,5/1}{\node at (0,\y) {\r};}
\foreach \c in {1,...,10}{\node at (\c,0) {\c};}
\draw[->,gray] (2,5.6)--(2,6.4) node[above] {corridor};
\draw[->,gray] (9,5.6)--(9,6.4) node[above] {corridor};
\end{tikzpicture}
\caption{The lower part of the win condition of \cite[Figs.~7, 10]{bc26} in the neutral state, rows $1$--$5$ from the top. White's win group (block of rows $2$--$4$, columns $2$--$5$, and the corridor up from column $2$) has the single liberty $(3,4)$; Black's win group is its mirror image, with liberty $(3,7)$. The corridors continue upwards between walls of the opponent's colour.}\label{fig:win}
\end{figure}

\paragraph{Strategy.} \emph{Phase 1.} After a capture White moves first; Black's next move is a $\times$ point, and the move after joins the capture stone at a join point. Before these White has made at most one, respectively two, plays, so one of the two $\times$ points and one of the three join points is still free. The capture stone, whose four neighbours are points of $R$ and empty right after the capture, keeps at least two liberties until it is joined, since White needs four plays to take it and has had at most two. (The order is a convenience: had Black joined first at $(2,4)$ or $(4,4)$, it would connect its win group on its next move through whichever of $(2,5)$, $(3,5)$, $(4,5)$ White left free.) After a suicide of White's win group, $R$ is empty and Black is to move: Black plays a $\times$ point, then one of $(2,4)$, $(4,4)$, $(3,5)$, then one of $(2,3)$, $(4,3)$, $(3,2)$, $(3,4)$, each adjacent to the living chain by then; White has made at most one, respectively two, plays in between, so a free point exists each time. After Phase 1 every point of $R$ is adjacent to Black's living chain. \emph{Phase 2.} While White has a stone in $R$, Black plays on a liberty of a White chain in $R$; otherwise Black passes.

\paragraph{Black's plays in $R$ are legal and never captured.} Each is joined to Black's living chain when played (the capture stone is safe until joined), so it is not a suicide and is never captured. Hence the set $T$ of Black stones in $R$ never shrinks, and each Black play in $R$ enlarges it. Before the capture or suicide, $T\subseteq\{\text{capture point}\}$ on every board of the game and of the setup: in the game $R$ is filled by White's group, and Black's only play into $R$ is the capture; in the setup, the win-cycle states of \cite[Constr.~5.7, Figs.~12--15]{bc26} have the capturer's stone in $R$ only at the capture point ($(3,4)$ in Figs.~13--14 for Black, $(3,7)$ in Figs.~14b--15 for White), the rebuilds put each player's stones only in its own region, the $\times$ points never hold the capturer's stone, and the build-up boards carry subsets of the stones of the first configuration board, with no capture. After Black's first play in $R$ following the capture or suicide, $T$ contains a point other than the capture point, and $T$ then grows strictly with each Black play in $R$. So every Black play in $R$ creates a board that never occurred, and is legal under SSK, NZ and NSSK. Black's passes are always legal.

\paragraph{$R$ ends as Black's area.} Every White chain in $R$ has all its liberties in $R$, since the boundary of $R$ is Black's living chain, and each of them is adjacent to that chain after Phase 1, so Black can always fill one. White cannot make an eye in $R$, since every point of $R$ is next to a Black stone; cannot reach seki, since Black's filling plays never take its two-eyed chain below two liberties; and has no ko, since Black's stones in $R$ are never captured. Under NZ, and under NSSK with suicide allowed, White's suicides remove only White stones. Black passes only when White has no stone in $R$, and the game ends with two consecutive passes, one of them Black's, on one board; so at the end $R$ holds only Black stones and empty points bordered by Black stones. Black makes at most $|R|$ plays in $R$, and the game is finite under every rule.

\paragraph{Count.} At the end the points of both win groups, liberties included, are Black's area: more than $2(4(n+K)+2+|\xi|+\Delta_f)$. White's area in the gadget interiors is at most their size, $4$ per 4-move cycle and $2$ per ko, so at most $4(n+K)$; this bound needs no agreement about dead stones. On the remaining points White leads by at most $\Delta_f$ throughout: Black's groups there are never captured, every empty point there is a single-point eye, so a White play there either fills a White eye (no change of area) or is a suicide (illegal under AGA rules; removed at once under NZ and NSSK with suicide allowed), and White's multi-stone suicides remove only White stones. Hence
\[
\mathrm{area}(\mathrm{Black})-\mathrm{area}(\mathrm{White})>4(n+K)+4+2|\xi|+\Delta_f>\xi.
\]
Bl\"aser and Czerner's margin, more than $4(n+2)+2$ stones \cite[p.~16]{bc26}, is the case $K=2$, $\xi=0$ with their stone balance; under area scoring the eyes count too, hence $\Delta_f$. The win-group size is a free parameter of \cite[Constr.~5.4]{bc26} (``We extend the groups such that capturing them yields more points than the opponent can gain'', p.~15): lengthening both corridors by inserting copies of a corridor row (six Black and six White wall stones besides the two corridor points) keeps the walls balanced, and the taller board is completed to a square by the balanced filler, so $\Delta_f\le1$ at every size, and a win-group size polynomial in $n$ meets the margin. Bl\"aser and Czerner's own proof argues physically as well (``Black captures every further stone White plays into the captured area'', p.~16). Before any capture the player who wins Static Geography never passes (Lemma~\ref{lem:sg}), so under that player's strategy no game ends on an uncaptured neutral board. \qed

\section{Proof of Lemma~\ref{lem:circuit}}\label{app:circuit}

Parsing a board as a configuration is as in \cite[Cor.~5.12]{bc26}. Let the sequence of \cite[Thm.~5.13]{bc26} run over the cycles $1,\dots,m$ (the $n$ 4-move cycles and the win cycle, the last innermost), with lengths $L_j$ and start state $x=(x_1,\dots,x_m)$. \cite[Cor.~5.14]{bc26} fixes $x$ by advancing each cycle backwards from the target $\sigma_k$ by its total number of advances, which is $(L_j-1)\prod_{l<j}L_l\bmod L_j$. By the proof of \cite[Thm.~5.13]{bc26}, the block of the prefix element of rank $t$ starts the innermost cycle at $x_m-t\pmod{L_m}$: each block makes $L_m-1$ advances, and the next block starts from the state where the last one ended. Hence the rank of $\sigma$ is $r_m$, where
\[
r_1=(\sigma_1-x_1)\bmod L_1,\qquad r_j=r_{j-1}L_j+\bigl((\sigma_j-x_j+r_{j-1})\bmod L_j\bigr),
\]
and the play from rank $r$, with $t=\lfloor r/L_m\rfloor$ and $u=r\bmod L_m$, advances cycle $m$ from state $x_m-t+u$ if $u<L_m-1$, and is otherwise the play from rank $t$ of the prefix sequence. All numbers are below $\prod_jL_j\le4^nL_w$, with $L_w$ the length of the win cycle, which is polynomial, so all arithmetic is on integers of $\poly(n)$ bits. The index is $i=r_m+1$, and $\col_i$ and $\col_{i-1}$ are the fixed colours of the plays from ranks $i-1$ and $i-2$. With $C'(\sigma)$, computed from $C$ and the parity, this decides the list of Lemma~\ref{lem:record}. The build-up situations are polynomially many and hard-wired. All steps are polynomial-time computations, hence polynomial-size circuits constructible in polynomial time. \qed

\section{Proof of Lemma~\ref{lem:nz}(d)}\label{app:safe}

We use the encoding of \cite[Remark~6.6, Constr.~6.8, Tables~1--3]{bc26}: each Hypercube symbol becomes a pair of Static Geography symbols, $\mathrm B\rightsquigarrow\mathrm{AB}$, $\mathrm W\rightsquigarrow\mathrm{BD}$, $0\rightsquigarrow\mathrm{AB}$, $1\rightsquigarrow\mathrm{CD}$; an edge of the Hypercube Game becomes a path that changes one pair through intermediate values (player transitions, Table~1; bit transitions with Black, Table~2, and with White, Table~3, as current player), and all other vertices are premarked. Assume the Hypercube start has player B. Then the Static Geography start has player pair AB, and since every encoding bit pair (AB or CD) has parity $1$, $\pi(v)=\mathrm{Black}$ at an encoding $v$ iff its player pair is AB. The unmarked vertices are the encodings (player pair in $\{\mathrm{AB},\mathrm{BD}\}$, bit pairs in $\{\mathrm{AB},\mathrm{CD}\}$) and the path vertices (one active pair at an intermediate value of Tables~1--3, the other pairs at encoding values).

Let $v$ be unmarked with White to move, $v_i=\mathrm C$, and $u=v[i:=\mathrm B]$. If the C lies in a pair at its encoding value, that is a bit pair CD, then $u$ has that pair equal to BD, which is not an encoding value of a bit pair: if $v$ already had an active pair, $u$ has two non-encoding pairs and is premarked; if $v$ is an encoding, White to move means its player pair is BD, and a bit pair BD occurs only on paths with Black as current player (Table~2), so $u$ is premarked. If the C lies in the active pair: in Tables~1 and~2 every row with a C in the pair (BC, CD) has Black to move; in Table~3 the only White row with a C is (BC, White), giving BB on a bit path with White as current player, and BB occurs only with player pair AB (Table~2) or as a player pair (Table~1), so $u$ is premarked. Hence the instance is NZ-safe. Restricting the edge set of the Hypercube Game only shrinks the set of unmarked vertices, so NZ-safety holds for every edge subset; a computer check confirms that no extra edge enters an unmarked vertex for $1$ to $4$ Hypercube bits with all edges present (Appendix~\ref{app:checks}). \qed

\section{Proofs for Section~\ref{sec:cycles}}\label{app:cycles}

\begin{proof}[Proof of Proposition~\ref{prop:c3}]
Let Black's plays be at $y_1,y_2$ and White's at $z$, and let $C_1,C_2$ be the sets of white stones captured by the two black plays. Black stones: no black stone leaves at a black play, so the black stones of $P_2$ are those of $P_0$ plus $y_1,y_2$, and White's play must capture exactly $\{y_1,y_2\}$. White stones: $P_2$ has the white stones of $P_0$ minus $C_1\cup C_2$, and $z$ is empty in $P_2$ and white in $P_0$; hence $C_1\cup C_2=\{z\}$: exactly one of the black plays captures, and it captures exactly the stone at $z$, which is therefore a one-stone chain when captured. Also $y_2\neq z$, since after a black stone at $z$ White could not play there.

Case (i): the play at $y_1$ captures $z$. Then $y_1\sim z$ and $\lib_{P_0}(\{z\})=\{y_1\}$. In $P_2$ the chains of $y_1$ and $y_2$ have no liberty other than $z$, since they are captured by the play at $z$. If $y_1\not\sim y_2$, the stone $y_2$ is a chain by itself adjacent to $z$, so $y_2\neq y_1$ is empty in $P_0$ and adjacent to $z$: a second liberty of $\{z\}$ in $P_0$, a contradiction. So $y_1\sim y_2$, the captured chain is $\{y_1,y_2\}$ (exactly two stones are captured), and $y_2\not\sim z$ by bipartiteness. Put $u=z$, $s=y_1$, $t=y_2$.

Case (ii): the play at $y_1$ captures nothing and the play at $y_2$ captures $z$. Then $y_2\sim z$. If $y_1\not\sim y_2$, the stone $y_1$ is a chain by itself in $P_2$ with only liberty $z$, so in $P_1$, where $z$ is white and nothing else near $y_1$ differs, it has no liberty; as the play at $y_1$ captured nothing it was a suicide, which is illegal. So $y_1\sim y_2$, the captured chain is $\{y_1,y_2\}$, and $y_1\not\sim z$. Put $u=z$, $s=y_2$, $t=y_1$.

In both cases (a), (b) and (d) hold: in $P_0$ the liberties of $U$ are its empty neighbours, $s$ is one, $t$ is not adjacent, and $U$ is in atari at $s$ when Black captures it (in case (ii) after the play at $t$, which is not adjacent to $u$). (c): a neighbour of $u$ other than $s$ is not empty in $P_0$, since $U$ has the single liberty $s$, and not white, since $U$ is a one-stone chain, so it is black or off the board; a neighbour of $s$ or $t$ outside $\{u,s,t\}$ is not empty in $P_2$, since the chain $\{s,t\}$ has the single liberty $u$, and not black, since that chain has exactly two stones, so it is white or off the board.

The other order: a white chain next to $t$ other than $U$ is legal in $P_2$, where $s$ and $t$ are black, so it has a liberty outside $\{u,s,t\}$, and it has the same liberty in every position of the cycle. So from $P_0$ the play at $t$ is legal (liberty $s$) and captures nothing, and then the play at $s$ captures $U$ and gives $P_2$; from $P_0$ the play at $s$ captures $U$, and then the play at $t$ (liberty $u$) captures nothing and gives $P_2$. Either way White's capture at $u$ returns $P_0$, and the three positions are distinct.

(e): otherwise the fourth corner $d$ of the unit square on $u,s,t$ is on the board, with $d\sim u$, $d\sim t$ and $d\neq s$; by (c) it is black, as a neighbour of $u$ other than $s$, and white, as a neighbour of $t$ other than $s$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:rescue}]
(1) In $P_0$ the neighbours of $s$ are $u$ (white), $t$ (empty), and white stones or board edges (Proposition~\ref{prop:c3}(c)); so the play is legal with the liberty $t$ and captures nothing, since $s$ has no black neighbour. Since $u,s,t$ are collinear (Proposition~\ref{prop:c3}(e)) and $h,w\ge2$, $s$ has a third on-board neighbour $y$, white by Proposition~\ref{prop:c3}(c), in a chain $Y$. $Y$ is not adjacent to $u$, whose other neighbours are black or off the board, and in the legal position $P_2$, where $s$ and $t$ are black, $Y$ has a liberty $\ell$; so $\ell\notin\{u,s,t\}$, and $\ell$ is still empty after the rescue. $M\supseteq Y\cup\{s,u\}$ has the liberties $t$ and $\ell$.

(2) After the rescue the neighbours of $t$ are $s$ (white) and white stones or edges. A white chain next to $t$ other than $M$ has, by the same argument as for $Y$, a liberty outside $\{u,s,t\}$; $M$ has two liberties. So a black play at $t$ captures nothing and has no liberty.

(3) In $P_1$ the stone at $t$ has the neighbours $s$ (empty) and white stones or edges, and $U$ has the single liberty $s$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:c4}]
Let the black plays be at $a$ (from $P_0$) and $c'$ (from $P_2$), and the white plays at $x$ (from $P_1$) and $x'$ (from $P_3$). Two black stones are placed, so two are captured (Counting); each white play captures at least one, hence exactly one, and the two captured stones are those at $a$ and $c'$.

Case I: the play at $x$ captures the stone at $a$, and the play at $x'$ the stone at $c'$. So after Black's play at $a$ the stone $a$ is a one-stone chain with the single liberty $x$. Let $k$ be the number of white stones captured by the play at $a$. If $k=0$, then $P_2=P_0$ plus a white stone at $x$. If $k=1$, the captured stone $y$ is adjacent to $a$, so $y$ is a liberty of $a$, $y=x$, and White's recapture gives $P_2=P_0$, which is excluded. If $k=2$: two one-stone chains next to $a$ would give $a$ two liberties; so it is one chain $\{y_1,y_2\}$ with $y_1\sim a$, $x=y_1$, and $P_2$ is $P_0$ minus the white stone at $y_2$. $k\ge3$ is excluded, since the two black plays capture two white stones in all (Counting). The same holds for the second exchange, with captures $k'=2-k$. $(k,k')=(1,1)$ is excluded. $(k,k')=(2,0)$: $P_2=P_0-y_2$, and the second exchange adds a white stone at $x'$, so $x'=y_2$; the stone $c'$ has the single liberty $y_2$, so $c'\sim y_2$; in $P_0$ the chain $\{y_1,y_2\}$ has the single liberty $a$ (it is captured by the play at $a$), and $c'$ is empty in $P_0$ (its stone was just captured), so $c'=a$. Then $a\sim y_2$, $a\sim y_1$ and $y_1\sim y_2$: three pairwise adjacent points, which is impossible. $(0,2)$ is the same after rotating the cycle by one exchange.

Case II: the play at $x$ captures the stone at $c'$, so $c:=c'$ carries a black stone in $P_0$, and the play at $x'$ captures the stone at $a$. After Black's play at $a$ the stone $c$ is a one-stone chain with the single liberty $x$; so $a\not\sim c$, and the play at $a$ captured no stone next to $c$, since its point would be a second liberty of $c$, or equal to $x$, which is empty. Hence in $P_0$ the stone $c$ already has the single liberty $x$. By symmetry, in $P_2$ the stone $a$ has the single liberty $x'$. $P_2$ has a white stone at $x$ and $P_0$ has none; only Black's play at $c$ can remove it, so that play captures the stone at $x$; likewise the play at $a$ captures the stone at $x'$. Both black plays capture exactly these stones (two in all). Therefore $P_1=P_0+a-x'$ (black stone added at $a$, white stone removed at $x'$), $P_2=P_1+x-c$, and $P_3=P_2+c-x=P_1$. So the four positions are not distinct.
\end{proof}

\section{Computer checks}\label{app:checks}

The proofs above do not depend on computation except where a lemma says so (Lemma~\ref{lem:nz}(a), Remark~\ref{rem:repair}, Lemma~\ref{lem:nssk}(c), the search behind Table~\ref{tab:walks}, and the counterexamples of Remark~\ref{rem:attacker}). No proof of Sections~\ref{sec:reset}--\ref{sec:exchange} depends on computation: the checks of these sections, the last seven paragraphs below, test the statements on small cases, supply the counts quoted in Remarks~\ref{rem:qfirst} and~\ref{rem:forced} and in Section~\ref{sec:standing}, and give the toggle search of Section~\ref{sec:reading}, which is evidence only. All runs were single processes of about a minute or less.

\emph{Gadgets on real boards.} A rules engine implementing PSK, SSK, NZ and NSSK replayed the gadgets: the local plays of both colours in the 4-move cycle, the ko gadget and the lower part of the win condition, with frames held fixed, under suicide forbidden and allowed. With suicide forbidden there is no unintended transition; with suicide allowed the cycle has exactly the one of Lemma~\ref{lem:nz}(a), the ko gadget none, and the win gadget only the self-suicide of a win group. The local state graph of the cycle reachable from A has $31$ states, identical in two independent enumerations. On an $11\times8$ board with one cycle and two kos, a miniature setup is legal under PSK, SSK, NZ and NSSK; under SSK the premarked board occurs with both players to move; from the final board the ko plays and the play into a premarked board are illegal under SSK and NZ, and the latter is legal under NSSK (Lemma~\ref{lem:nssk}(a)); the suicide of Lemma~\ref{lem:nz}(a) is legal under NZ and returns the board to state B. Gadget searches: Remark~\ref{rem:repair}.

\emph{Configuration-level model.} A model of the setup and the game at the level of configurations, with captures of the win condition scored as wins (Proposition~\ref{prop:capture}), was run for $n=2$ cycles with $200$ random premarkings and $n=3$ with $20$. The SSK record of the setup equals the set of Lemma~\ref{lem:record} and the circuit of Lemma~\ref{lem:circuit} in every run, and the rank formulas of Appendix~\ref{app:circuit} agree with the generated sequence for $n=1,2,3$. Game values by exhaustive search: SSK with the setup record agrees with Static Geography in $200/200$ and $20/20$ instances, and so does SSK with $\Cboth$; NZ with the setup record agrees with Static Geography plus the extra White edges in $169/169$ instances, and with plain Static Geography on all $31$ NZ-safe instances, while $12$ of the $169$ instances that are not NZ-safe change value; NSSK with the two-ko setup record agrees in only $180/200$ and $12/20$, and with $\Cboth$ in $200/200$ and $20/20$. Instances of \cite[Constr.~6.8]{bc26} with $1$ to $4$ Hypercube bits and all edges present have no extra NZ edge into an unmarked vertex. The four-ko writer of Lemma~\ref{lem:writer4} is legal under NSSK, its record equals the circuit, and game values equal Static Geography in $40/40$ instances for $n=2$ and $12/12$ for $n=3$; the table was also checked row by row against items (i) and (ii) by an independent program. The four-ko writer was not replayed on a real board, and no full board with the win condition was simulated; the configuration model is faithful because kos, cycles and the win gadget are separated by living walls and the mechanics of each gadget were replayed on real boards. Phase 1 of the proof of Proposition~\ref{prop:capture} was checked exhaustively against every pair of White replies, with suicide forbidden and allowed.

\emph{Ko games.} Undirected Vertex Geography on the two-layer graphs of Lemma~\ref{lem:uvg} against the matching criterion: $300$ random instances with $n\in\{4,5\}$ and random vertex deletions, and independently $450$ instances with the ko game played directly on vectors ($n\in\{3,4,5\}$, random $S_0$, random exits, half with premarked vectors), with no mismatch. Lemma~\ref{lem:o2} with a defender-owned refresh: $300$ random instances with $n\in\{3,4\}$, A wins iff $E_A(S_0)$ in all. The instances of Remark~\ref{rem:attacker} were solved exhaustively by two independent programs. Premark-free Static Geography with the start counted as visited was solved for $n\le3$, all starts and both first movers (Corollary~\ref{cor:bare}).
\emph{Resets (Theorem~\ref{thm:reset}).} A program that does not use the matching criterion evaluates the unlimited-reset game through the recursion of (K1$'$) in Section~\ref{sec:routes}, each level a game search with explicit visited sets in which a reset at $y$ is valued by the previous level. On $200$ random instances ($n\in\{3,4,5\}$, random weight, random $E_P$ and $E_Q$), $79$ of them with $V_0$ neither empty nor the whole layer, and on $600$ instances ($209$ such), its win set equals $V_0$ in all. A third run of $300$ instances found no mismatch for (a), and with $Q$ first the value of $\Gamma'$ differs from the reset-free value in $53$ of them (Remark~\ref{rem:qfirst}). An independent program plays resets explicitly, with finite supplies $N\in\{0,1,2,3\}$, explicit visited sets, both first movers and $P$ raising or lowering at random, and compares the result with (a) and (b), computed from its own sets $\GD$: no mismatch over $5{,}968$ and $43{,}644$ starts ($200$ and $1{,}500$ instances); in $64$ of $300$ instances resets change the value with $Q$ first. With a reset forced after every round, the win set is a proper subset of $V_0$ in $32$ of $200$ and in $81$ of $600$ random instances, and never a non-subset (Remark~\ref{rem:forced}). The four instances of Remark~\ref{rem:attacker} agree with Theorem~\ref{thm:reset}(a): for instance (ii) with $n=4$, A wins without refreshes (A adds $c$, D is forced to $\{b,c\}$, A adds $d$, and D has no move that does not lose), and instance (i) is an A loss without refreshes.

\emph{Passes (Theorem~\ref{thm:pass}).} A game search with explicit visited sets and real passes, two passes ending the game, was compared with the static chain of Proposition~\ref{prop:chain} on $400$ and on $1000$ random instances ($n\in\{3,4\}$, random $E_A$, $E_D$ and $g$, random start and first mover), with no mismatch; a run with $n=5$ was stopped unfinished. An independent program builds the static chain as Proposition~\ref{prop:chain} defines it, with pendants from the sets $\GD$ of the neighbouring windows and the winner by the matching criterion, and compares it with explicit game search with real passes, for every start and both first movers: no mismatch on $150$ and $600$ instances with random $g$ ($3{,}248$ and $13{,}072$ starts) and on $150$ instances with threshold $g$ as in Lemma~\ref{lem:equal} ($3{,}232$ starts). In $57$ of $300$ instances passes change the value against the game in which passes lose.

\emph{Coupled kos.} Example~\ref{ex:coupled} was replayed with the rules engine, suicide forbidden: the states reachable by two-way edges are the three listed, joined by four capture plays, and the fourth product state is not reachable.

\emph{Capture cycles on whole boards.} The full position graph of PSK-NS was built for small boards with real chains: $57$ legal positions on $2\times2$ and $12675$ on $3\times3$, the known counts \cite{tf07}, and $321689$ on $3\times4$; every cycle found was re-verified with the rules engine. Cycles with word Black, Black, White: $160$ on $3\times3$, none on $2\times4$, $8$ on $2\times5$, $208$ on $2\times6$, $3664$ on $3\times4$, and $272$, $2432$, $21248$ on $1\times8$, $1\times10$, $1\times12$; half are in each order, with captures $(1,0,2)$ or $(0,1,2)$. Proposition~\ref{prop:c3}(a)--(d), the closing of the other order, and Corollary~\ref{cor:rescue}(1)--(3) where $h,w\ge2$ hold in every case. The rescued chain has $2$ liberties in $112$ and $3$ in $48$ cases on $3\times3$, $2$ in all $8$ on $2\times5$, $2$ in $200$ and $3$ in $8$ on $2\times6$, and $2$, $3$, $4$, $5$ liberties in $1944$, $1440$, $272$, $8$ cases on $3\times4$; on $1\times n$ it always has one. A second listing, of every closed walk Black, Black, White without structural assumptions, gives the same cycles on $3\times3$, $2\times5$, $2\times4$, $1\times8$ and $1\times10$. Closed walks Black, White, Black, White in which both white plays capture: none through four distinct positions on $3\times3$, $2\times5$, $2\times6$, $3\times4$ (all $3^{12}$ start positions), $1\times8$, $1\times10$ and $1\times12$; those with $P_2\neq P_0$ ($16$, $16$, $124$, $368$, $46$, $492$, $5140$ of them) all have $P_3=P_1$, and all four of their plays are simple-ko captures (Proposition~\ref{prop:c4}). Alternating $4$-cycles through four distinct positions: none on $3\times3$, $2\times4$, $2\times5$; $8$ on $2\times6$, $264$ on $3\times4$, and $92$, $816$, $7204$ on $1\times8$, $1\times10$, $1\times12$; all have captures $0,0,2,2$ in cyclic order. Alternating $6$-cycles in which every white play captures: none on $3\times3$, $2\times5$, $1\times8$, $1\times10$; $16$ on $1\times12$, all triple kos (six simple-ko captures). On every legal position of $3\times3$, $2\times5$ and $3\times4$, the equivalence of Lemma~\ref{lem:preempt}, its ``in particular'' clause ($392110$ cases on $3\times4$) and the first part of Lemma~\ref{lem:parry} ($294448$ cases on $3\times4$) hold without exception. Census of the $4$-cycles with word Black, Black, Black, White, each black step classified (Section~\ref{sec:standing}): $322$ on $1\times8$, of which $90$ have no black step that White can pre-empt with a chain of at least two liberties, every pre-emption being a self-atari; $200$, $1972$, $5552$ and $16800$ on $3\times3$, $2\times5$, $3\times4$ and $2\times6$, of which $72$, $760$, $756$ and $5976$ have no quiet-placement step in the sense of Lemma~\ref{lem:preempt}, each of these with some step that White can pre-empt with a chain of at least two liberties.

\emph{Capture cycles in windows.} Windows with walls that are never captured: $1\times4$ strips ($2304$ layouts), $1\times5$ strips ($9216$), $1\times6$ strips with equal top and bottom walls ($576$), $2\times2$ blocks ($256$) and $2\times3$ blocks ($1024$), cycles of length at most $6$. Alternating cycles that are not ko-composite: of length $4$ only with captures $0,0,2,2$ ($16$, $160$ and $480$ cycles in the three strip families, none in the blocks); of length $6$ with captures $(0,0,3,0,0,3)$ in $2\times3$ blocks ($16$) and in $1\times6$ strips ($40$), and $(0,0,0,0,3,3)$, $(0,0,2,0,1,3)$, $(0,0,3,1,0,2)$ in $1\times6$ strips ($64$, $16$, $16$); none in which one colour always captures. Cycles of length at least $3$ in which every play captures: only the word Black, Black, White, White with four single captures, all simple-ko captures ($4$ in $2\times3$ blocks, $48$ in $1\times5$ strips, $128$ in the $1\times6$ family, none in $1\times4$ strips and $2\times2$ blocks).

\emph{A $3$-cycle bit on a real board.} The rules engine, positional superko with suicide forbidden, replayed a black-owned $3$-cycle bit on a $7\times9$ board with real chains: $u,s,t$ in a row, a white chain with a one-point eye whose capture is the threat, and a black wall with many outside liberties. At $x=1$ White's play at $u$ is a suicide and his plays at $t$ and at the eye are self-ataris. Black's set right after a reset is illegal (repetition). After the set and a white pass, the reset makes White's capture at $u$ illegal (repetition), and Black then captures twelve stones (Lemma~\ref{lem:forced}); with a white play elsewhere in place of the pass, the same sequence is legal. The rescue of Corollary~\ref{cor:rescue} is legal, leaves a chain with two liberties, and makes Black's play at $t$ a suicide. With an independent simple ko added, the line Black $t$, White pass, Black $s$ (capturing $U$), White takes the ko, Black pass, White $u$ (capturing two), Black $s$ (the set), White pass, Black $t$ ends with an illegal reset (repetition): the position after the reset was visited earlier, with the gadget in state $P_2$ (Corollary~\ref{cor:bit}).

\emph{Toggle search.} The model is a local game in which the walls are split into components, each alive or with one eye, capturing any wall chain wins, and a play elsewhere is allowed (it also lifts the basic-ko ban). For every alternating cycle that is not ko-composite, every rotation with Black as owner and every choice of weak wall components, the search required: at each quiet position neither side can force a capture; each owner move is a threat, that is, after a play elsewhere the owner forces a capture, slow threats included; the cycle reply is the only parry; the owner has no other threat there; and the opponent has no threat there. Windows: $1\times4$ strips ($8$ layouts with such cycles, all choices of weak components), $1\times5$ strips ($80$, all choices), $2\times3$ blocks ($4$, all choices) and $1\times6$ strips with equal top and bottom walls ($128$ layouts, at most two weak components). No toggle was found. In no $4$-cycle are both exchanges forced: at best one exchange meets all five conditions, and the other black move is then not a threat. The best case found is a $6$-cycle whose first two exchanges are forced with single parries, while at the middle state Black has two further threats and his third cycle move is not a threat. These windows and this wall model only; the search is evidence, not proof.


\begingroup\small
\begin{thebibliography}{99}\setlength{\itemsep}{1.5pt}\setlength{\parskip}{0pt}

\bibitem{aga91} American Go Association. AGA Concise Rules of Go (1991). usgo.org PDF as archived on 2020-01-14: \url{https://web.archive.org/web/20200114034153/https://www.usgo.org/sites/default/files/pdf/conciserules.pdf}.

\bibitem{berkowitz84} S.~J.~Berkowitz. On computing the determinant in small parallel time using a small number of processors. \href{https://doi.org/10.1016/0020-0190(84)90018-8}{\emph{Inform. Process. Lett.} \textbf{18}(3), 147--150 (1984)}.

\bibitem{bc26} M.~Bl\"aser and F.~Czerner. Go under Chinese rules with a succinct game history is complete for exponential space. \href{https://doi.org/10.48550/arXiv.2611.18201}{arXiv:2611.18201v1} (2026); a preliminary version is announced for the Proceedings of SODA 2027.

\bibitem{borodin77} A.~Borodin. On relating time and space to size and depth. \href{https://doi.org/10.1137/0206054}{\emph{SIAM J. Comput.} \textbf{6}(4), 733--744 (1977)}.

\bibitem{bga} British Go Association. Comparison of some Go rules (last updated 4 December 2017). \url{https://www.britgo.org/rules/compare.html}.

\bibitem{bft21} K.~W.~Burke, M.~T.~Ferland, and S.-H.~Teng. Winning the war by (strategically) losing battles: settling the complexity of Grundy-values in undirected geography. In \emph{2021 IEEE 62nd Annual Symposium on Foundations of Computer Science (FOCS)}, 1217--1228 (2021). \href{https://doi.org/10.1109/FOCS52979.2021.00119}{doi:10.1109/FOCS52979.2021.00119}; \href{https://arxiv.org/abs/2106.02114v1}{arXiv:2106.02114v1}.

\bibitem{ct01} M.~Cr\^a\c{s}maru and J.~Tromp. Ladders are PSPACE-complete. In \emph{Computers and Games (CG 2000)}, LNCS \textbf{2063}, 241--249. Springer (2001). \href{https://doi.org/10.1007/3-540-45579-5_16}{doi:10.1007/3-540-45579-5\_16}.

\bibitem{dh09} E.~D.~Demaine and R.~A.~Hearn. Playing games with algorithms: algorithmic combinatorial game theory. In M.~H.~Albert and R.~J.~Nowakowski (eds.), \emph{Games of No Chance 3}, MSRI Publications \textbf{56}, 3--56. Cambridge University Press (2009). \href{https://doi.org/10.1017/cbo9780511807251.002}{doi:10.1017/cbo9780511807251.002}; \href{https://arxiv.org/abs/cs/0106019v2}{arXiv:cs/0106019v2}.

\bibitem{fgt16} S.~Fenner, R.~Gurjar, and T.~Thierauf. Bipartite perfect matching is in quasi-NC. In \emph{STOC 2016}, 754--763 (2016). \href{https://doi.org/10.1145/2897518.2897564}{doi:10.1145/2897518.2897564}; journal version \emph{SIAM J. Comput.} \textbf{50}(3) (2021), \href{https://doi.org/10.1137/16M1097870}{doi:10.1137/16M1097870}. Cited from \href{https://arxiv.org/abs/1601.06319v2}{arXiv:1601.06319v2}.

\bibitem{fsu93} A.~S.~Fraenkel, E.~R.~Scheinerman, and D.~Ullman. Undirected edge geography. \href{https://doi.org/10.1016/0304-3975(93)90026-P}{\emph{Theoret. Comput. Sci.} \textbf{112}(2), 371--381 (1993)}.

\bibitem{hearn06} R.~A.~Hearn. \emph{Games, Puzzles, and Computation}. PhD thesis, Massachusetts Institute of Technology (2006). \href{https://hdl.handle.net/1721.1/37913}{hdl:1721.1/37913}.

\bibitem{ls80} D.~Lichtenstein and M.~Sipser. GO is polynomial-space hard. \href{https://doi.org/10.1145/322186.322201}{\emph{J. ACM} \textbf{27}(2), 393--401 (1980)}.

\bibitem{lp86} L.~Lov\'asz and M.~D.~Plummer. \emph{Matching Theory}. Annals of Discrete Mathematics \textbf{29}. North-Holland, Amsterdam (1986).

\bibitem{nz} New Zealand Go Society. New Zealand Rules of Go, with Explanation (page dated 22 January 2017). \url{https://go.org.nz/index.php/about-go/new-zealand-rules-of-go}.

\bibitem{rob83} J.~M.~Robson. The complexity of Go. In R.~E.~A.~Mason (ed.), \emph{Information Processing 83, Proceedings of the IFIP 9th World Computer Congress}, 413--417. North-Holland/IFIP (1983).

\bibitem{rob84} J.~M.~Robson. Combinatorial games with exponential space complete decision problems. In \emph{Mathematical Foundations of Computer Science 1984}, LNCS \textbf{176}, 498--506. Springer (1984). \href{https://doi.org/10.1007/BFb0030333}{doi:10.1007/BFb0030333}.

\bibitem{sty15} A.~Saffidine, O.~Teytaud, and S.-J.~Yen. Go complexities. In \emph{Advances in Computer Games (ACG 2015)}, LNCS \textbf{9525}, 76--88. Springer (2015). \href{https://doi.org/10.1007/978-3-319-27992-3_8}{doi:10.1007/978-3-319-27992-3\_8}.

\bibitem{sc79} L.~J.~Stockmeyer and A.~K.~Chandra. Provably difficult combinatorial games. \href{https://doi.org/10.1137/0208013}{\emph{SIAM J. Comput.} \textbf{8}(2), 151--174 (1979)}.

\bibitem{tt} J.~Tromp. The logical rules of Go (Tromp--Taylor rules). \url{https://tromp.github.io/go.html}.

\bibitem{tf07} J.~Tromp and G.~Farneb\"ack. Combinatorics of Go. In \emph{Computers and Games (CG 2006)}, LNCS \textbf{4630}, 84--99. Springer (2007). \href{https://doi.org/10.1007/978-3-540-75538-8_8}{doi:10.1007/978-3-540-75538-8\_8}. Page references are to the authors' revised version of January 31, 2016, \url{https://tromp.github.io/go/gostate.pdf}.

\bibitem{wolfe02} D.~Wolfe. Go endgames are PSPACE-hard. In R.~J.~Nowakowski (ed.), \emph{More Games of No Chance}, MSRI Publications \textbf{42}, 125--136. Cambridge University Press (2002). \href{https://doi.org/10.1017/9781316135167.011}{doi:10.1017/9781316135167.011}.

\bibitem{zhang19} Z.~Zhang. A note on computational complexity of kill-all Go. \href{https://arxiv.org/abs/1911.11405v1}{arXiv:1911.11405v1} (2019).

\end{thebibliography}\endgroup
\end{document}